\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\setlist{leftmargin=2.2em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Li}{\operatorname{Li}_2}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\tv}{\tilde v}

\title[A two-variable family containing the fifth-order mock theta functions, I]{A two-variable family containing the fifth-order mock theta functions, I: the exact formula and the volume rule}
\author{Mario Klingemann}
\address{Munich, Germany}
\date{25 December 2026}

\begin{document}

\begin{abstract}
The series $F(z;q)=\sum_{n\ge0}z^nq^{n(n+1)/2}(-q;q)_n$ contains Ramanujan's fifth-order mock theta functions $\psi_1$ ($z=1$) and $\psi_0$ ($z=q$). We prove an exact formula for it, for every $z$ and every $q$ in the unit disc: $F(z;q)$ is a state integral of Faddeev's quantum dilogarithm with a kernel, plus two state integrals without kernel times the series of the same kind at the dual nome. The state integrals without kernel are bilinear in a Nahm sum of rank one with a Jacobi variable. From the formula we derive the behaviour of $F(z;q)$ at the roots of unity $q=e^{2\pi i/X}$ with $X$ even, where the series is a finite sum: for $|z|=1$, $z\ne1$, it grows like $e^{X\Vol(z)/2\pi}$, where $\Vol(z)$ is the volume of the ideal hyperbolic tetrahedron with shape parameter $-\overline W$, $W^2+W=1/z$, with an explicit leading term. The proof is a saddle-point analysis on explicit contours and does not depend on computation. At $z=1$ and $z=q$ the volume is $0$, the state integrals become entries of the $S$-matrix of the Rogers--Ramanujan functions, the kernel integral becomes a Mordell integral, and the formula becomes the classical transformation laws of the fifth-order mock theta functions. All theorems of this paper are formalised in Lean~4. This is the first part of a planned series; the further parts are to treat the modular group, the continuation across the real axis, and all roots of unity.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The family}
For $|q|<1$ and $z\in\C$ let
\begin{equation}\label{eq:F}
F(z;q)=\sum_{n\ge0}z^n\,q^{n(n+1)/2}\,(-q;q)_n,\qquad \check F(v;q)=\sum_{n\ge0}\frac{v^n\,q^{n^2+n}}{(-q;q)_n}.
\end{equation}
Both are entire functions of the first variable. Ramanujan's fifth-order mock theta functions $\psi_1,\psi_0,f_1,f_0$ are
\[
\psi_1(q)=F(1;q),\qquad\psi_0(q)=q\,F(q;q),\qquad f_1(q)=\check F(1;q),\qquad f_0(q)=\check F(1/q;q).
\]
At $z=-1$ the series $F(-1;q)=\sum_n(-1)^nq^{n(n+1)/2}(-q;q)_n$ is of a different kind: its coefficients grow, and it is not a mock theta function (Remark \ref{rem:minus}). The variable $z$ joins the two. With a second parameter, $\mathfrak F(z,y;q)=\sum_nz^nq^{n(n+1)/2}(y;q)_n$, the family also contains the fifth-order functions $\varphi_0,\varphi_1$; this paper keeps $y=-q$, and the second variable is planned for Part II.

\subsection{Results}
Write $q=e^{2\pi ix}$ with $\im x>0$, and $p=e^{-\pi i/x}$ for the dual nome. Theorem \ref{thm:exact} is an exact formula
\[
F(z;q)=i\,P\,e^{-\pi ia}\Bigl[J(a/b)-I\bigl((a-1)/b\bigr)\,\cW(T;p)+p\,T\,I(a/b)\,\cW(p^2T;p)\Bigr],\qquad z=e^{2\pi ia},
\]
for every $a\in\C$. Here $I$ and $J$ are integrals over a line of a Gaussian divided by Faddeev's quantum dilogarithm, $J$ with the additional kernel $1/(1+e^{2\pi y/b})$, the factor $P$ is elementary, $T=e^{\pi i(2a-1)/x}$, and $\cW(T;p)=\sum_k(-T)^kp^{k^2+k}(p;p^2)_k$ is a series of the same shape as $F$ at the dual nome. Theorem \ref{thm:bilinear} evaluates $I$ as a bilinear expression in the series $H(y;q)=\sum_my^mq^{m^2/4}/(q;q)_m$ at $q$ and at $p^2$.

For $0<a<1$ the three terms behave differently as $x\to0$: the integral with the kernel stays bounded on the real axis, $I((a-1)/b)$ grows and $I(a/b)$ decays, both with the exponential rate $\Vol(z)/|t|$, $t=-2\pi ix$, where $\Vol(z)$ is the volume of an ideal tetrahedron (Theorem \ref{thm:integrals}). At $x=1/X$ with $X$ even the series $F$ terminates and the dual series are trivial, and the formula holds on the real axis with Faddeev's function at real $b$ (Theorem \ref{thm:even}). Together these give the volume rule (Theorem \ref{thm:volume}):
\[
\lim_{X\to\infty,\ X\ \mathrm{even}}\frac1X\log\bigl|F(z;e^{2\pi i/X})\bigr|=\frac{\Vol(z)}{2\pi}\qquad(|z|=1,\ z\ne1),
\]
with an explicit leading term and bounds for the three errors. At $z=-1$ the tetrahedron is the regular one, and $\Vol(z)\to0$ as $z\to1$.

At $z=1$ and $z=q$ (Theorem \ref{thm:classical}) the four state integrals that occur are powers of $q$ and $p$ times $\frac2{\sqrt5}\sin\frac\pi5$ and $\frac2{\sqrt5}\sin\frac{2\pi}5$, the dual series are again fifth-order mock theta functions, and the kernel integrals are Mordell integrals; the exact formula is then the set of the classical transformation laws of $\psi_1,\psi_0,f_1,f_0$ (Zwegers \cite{Zw}; with Mordell integrals, Gordon and McIntosh \cite{GM}). So along the family one kernel integral passes from a Mordell integral at $z=1$ to the Borel sum of a divergent series at $z=-1$, and the state integrals pass from being $S$-matrix entries to carrying a hyperbolic volume.

\subsection{Context, and what is not claimed}
The structure of the formula is the one found by Garoufalidis, Gu, Mari\~no and Wheeler \cite[\S2.2 and Theorem 7]{GGMW} for the figure-eight knot: there the matrix of $q$-series is completed by a trivial column $(1,0,0)^T$, and the new entries are state integrals with the kernel $\tanh(\pi y/b)$ that factorise into a $q$-series plus products of $q$-series and series at the dual nome. Our kernel is $1/(1+e^{2\pi y/b})=\frac12(1-\tanh(\pi y/b))$. State integrals that are bilinear in Nahm sums are treated by Garoufalidis and Kashaev \cite{GK}, Garoufalidis and Zagier \cite{GZ} and Wheeler \cite{W}. The integrals of \cite{GK} are $\int\Phi_b(y)^Be^{-A\pi iy^2}dy$ with natural numbers $B>A>0$; by the inversion relation our $I(u)$ is of this form with $B=1$, $A=2$ and a linear term in the exponent, which is outside that range: the contour of \cite{GK} has to be turned, the contour cannot be closed (Remark \ref{rem:noclose}), and the bilinear formula of Theorem \ref{thm:bilinear} comes from two Gaussian integrals and the Fourier transform of $\Phi_b$ instead of a sum of residues.

The family treated here does not come from a knot, has a continuous Jacobi variable, and ends in Ramanujan's functions. The laws at $z=1$ are not new. We did not find the family with $z$ as a variable, a state integral of Faddeev's function for a mock theta function, or a growth rate at $e^{2\pi i/X}$ given by the volume of a tetrahedron that depends on a parameter. The search behind this sentence went through the papers citing \cite{GGMW}, \cite{GK}, \cite{GZ} and three papers on resurgence and modularity of mock theta functions (266 candidates, most of them judged by title and abstract; the record is in the project repository). It is partial, and nothing here is a claim of priority. The nearest results we know are the asymptotics of Nahm sums at roots of unity of Garoufalidis and Zagier \cite{GZ2}, where twisted Nahm sums occur with a fixed root of unity as twist.

\subsection{Status of the claims}
Every proof in this paper was written by an AI system and checked by a second one with programs of its own; none has been read by a mathematician. The proofs are complete arguments in the sense of the text: where a statement of the literature is used it is named, with the place where it is printed. The six theorems of Section \ref{sec:setting}, Proposition \ref{prop:J} and Corollary \ref{cor:relative} are formalised in Lean~4, without assumptions; Section \ref{sec:comp} has the declarations and says which of the lemmas are formalised as well. All statements are also tested numerically from the definitions (Section \ref{sec:comp}).

\section{Setting and statements}\label{sec:setting}

\subsection{Variables}
Throughout, $x$ is a point of the upper half-plane $\HH$ or, where this is said, a positive real number; $b=\sqrt x$ with $0\le\arg b<\pi/2$, and
\[
q=e^{2\pi ix},\qquad p=e^{-\pi i/x},\qquad t=-2\pi ix,\qquad c_b=\tfrac i2\,(b+1/b).
\]
So $q=e^{-t}$ and $p=e^{-2\pi^2/t}$, and $|q|,|p|<1$ for $x\in\HH$. Fractional powers are defined through $x$: $q^\alpha=e^{2\pi ix\alpha}$ and $p^\alpha=e^{-\pi i\alpha/x}$. For $a\in\C$ we write
\[
z=e^{2\pi ia},\qquad\zeta=e^{\pi ia},\qquad\tilde\zeta=e^{\pi ia/x},\qquad T=p\,\tilde\zeta^{\,2}=e^{\pi i(2a-1)/x}.
\]
Replacing $a$ by $a\pm1$ leaves $z$ unchanged and replaces $(\zeta,\tilde\zeta,T)$ by $(-\zeta,\ \tilde\zeta p^{\mp1},\ Tp^{\mp2})$.

\subsection{Faddeev's quantum dilogarithm and the integrals}
For $x\in\HH$ and $y\in\C$ let
\begin{equation}\label{eq:Phi}
\Phi_b(y)=\frac{(-q^{1/2}e^{2\pi by};q)_\infty}{(-p\,e^{2\pi y/b};p^2)_\infty}.
\end{equation}
This is Faddeev's quantum dilogarithm \cite{F}, in the normalisation of \cite[(21)]{FKV} and \cite[(44)]{AK} (the $q$ and $\bar q$ of these papers are our $q^{1/2}=e^{\pi ix}$ and $p$); for real $x>0$ it is defined by Faddeev's integral (Section \ref{sec:faddeev}), which agrees with \eqref{eq:Phi} for $x\in\HH$. Fix $\delta$ with $0<\delta<\pi/2-\arg b$, let $L=e^{-i\delta}\R$, oriented by increasing real parameter, and for $u\in\C$ let
\begin{equation}\label{eq:IJ}
I(u)=\int_L\frac{e^{-\pi iy^2+2\pi uy}}{\Phi_b(y)}\,dy,\qquad
J(u)=\int_L\frac{e^{-\pi iy^2+2\pi uy}}{\Phi_b(y)\,\bigl(1+e^{2\pi y/b}\bigr)}\,dy .
\end{equation}
Both integrals converge absolutely and do not depend on $\delta$ (Section \ref{sec:kernel}). We call $I(u)$ a state integral and $J(u)$ the kernel integral. Let
\begin{equation}\label{eq:P}
P=\frac{(-q;q)_\infty}{b\,q^{1/8}\,(p;p^2)_\infty}=\frac{e^{\pi^2/(12t)+t/6}}{\sqrt2\;b},\qquad c=\frac{e^{-\pi i/4}}{\sqrt2}\;q^{-1/24}\,p^{1/12};
\end{equation}
the two forms of $P$ agree by the transformation law of the Dedekind eta function, since $(-q;q)_\infty=q^{-1/24}\eta(2x)/\eta(x)$ and $(p;p^2)_\infty=p^{1/24}\eta(-1/(2x))/\eta(-1/x)$. The second form defines $P$ for real $x>0$.

The dual series are
\begin{equation}\label{eq:W}
\begin{gathered}
\cW(T;p)=\sum_{k\ge0}(-T)^k\,p^{k^2+k}\,(p;p^2)_k,\\
\cG_0(T;p)=\sum_{k\ge0}\frac{T^{-k}\,p^{2k^2+k}}{(p;p^2)_k},\qquad \cG_1(T;p)=\sum_{k\ge0}\frac{T^{-k}\,p^{2k^2+3k}}{(p;p^2)_{k+1}} .
\end{gathered}
\end{equation}
With $\mathfrak F(z,y;q)=\sum_nz^nq^{n(n+1)/2}(y;q)_n$ we have $F(z;q)=\mathfrak F(z,-q;q)$ and $\cW(T;p)=\mathfrak F(-T,p;p^2)$: the dual series is the same function at the dual point, where the second argument $-q=q\,e^{\pi i}$ has become $p=(p^2)^{1/2}$.

\subsection{The exact formula}

\begin{theorem}\label{thm:exact}
Let $x\in\HH$ and $a\in\C$. Then
\begin{equation}\label{eq:exact}
F(z;q)=i\,P\,e^{-\pi ia}\Bigl[J(a/b)-I\bigl((a-1)/b\bigr)\,\cW(T;p)+p\,T\,I(a/b)\,\cW(p^2T;p)\Bigr],
\end{equation}
and
\begin{equation}\label{eq:exactcheck}
\check F(1/z;q)=-2i\,P\,e^{\pi ia}\Bigl[J(a/b)-I(a/b)\,\cG_0(T;p)+I\bigl((a+1)/b\bigr)\,\cG_1(T;p)\Bigr].
\end{equation}
\end{theorem}

\begin{theorem}\label{thm:bilinear}
Let $x\in\HH$ and $u\in\C$. Then $I(u)=c\,e^{-\pi iu^2/2}\,D(u)$ with
\begin{equation}\label{eq:D}
D(u)=\sum_{k,n\ge0}(-1)^{kn+n}\,e^{\pi iu(bk+n/b)}\,\frac{q^{k^2/4}\,p^{n^2/2+n}}{(q;q)_k\,(p^2;p^2)_n} .
\end{equation}
In terms of $H(y;q)=\sum_{m\ge0}y^mq^{m^2/4}/(q;q)_m$ and its even and odd parts $H_e$, $H_o$ in $y$,
\[
I(a/b)=c\,e^{-\pi ia^2/(2x)}\Bigl[H_e(\zeta;q)\,H(-\tilde\zeta p;p^2)+H_o(\zeta;q)\,H(\tilde\zeta p;p^2)\Bigr].
\]
\end{theorem}

Every $a$ with $e^{2\pi ia}=z$ gives a formula \eqref{eq:exact} for the same $F(z;q)$; two of them are related by the three-term relation of the state integrals (Proposition \ref{prop:rec}). For real $a$ we have $|T|=|p|^{1-2a}$, and for $0<a<1$ the terms of $\cW(T;p)$ and of $\cW(p^2T;p)$ after the first are small as $x\to0$. In this range the three terms of \eqref{eq:exact} are of three kinds: $J(a/b)$, whose kernel $e^{2\pi as}/(1+e^{2\pi s})$ in the variable $s=y/b$ decays on both sides; the state integral $I((a-1)/b)$, which grows as $x\to0$; and $I(a/b)$, which decays.

\subsection{The shape, the volume and the two state integrals}
Let $0<a<1$, so that $z$ lies on the unit circle and $z\ne1$. The equation
\begin{equation}\label{eq:shape}
W^2+W=\frac1z
\end{equation}
has no real root (a real root would make $z$ real, so $z=-1$, and $W^2+W+1$ has no real root), and its roots have the sum $-1$. Let $W$ be the root with $\im W>0$ and $W_1=-1-W$ the other one, and let $w_0=\operatorname{Log}W$, $w_1=\operatorname{Log}W_1$ with the principal logarithm, so $0<\im w_0<\pi$ and $-\pi<\im w_1<0$. With the Bloch--Wigner function $D_{BW}(\xi)=\im\Li(\xi)+\arg(1-\xi)\log|\xi|$ put
\[
\Vol(z)=\bigl|D_{BW}(-W)\bigr| .
\]
The function $D_{BW}$ is the Bloch--Wigner dilogarithm, and $D_{BW}(\zeta)$ is the signed volume of the ideal hyperbolic tetrahedron with vertices $\infty,0,1,\zeta$ \cite[\S3, \S4, formula (8)]{Za}; it is positive in the upper half-plane and $D_{BW}(\bar\zeta)=-D_{BW}(\zeta)$. Since $\im(-W)<0$, we have $\Vol(z)=-D_{BW}(-W)=D_{BW}(-\overline W)$: the volume of the ideal tetrahedron with shape parameter $-\overline W$. At $z=-1$, where $-\overline W=e^{\pi i/3}$, it is the regular one, of volume $1.0149416\ldots$, the maximum of $D_{BW}$. For $k\in\Z$ let
\begin{equation}\label{eq:V}
V_k(w)=-\frac{w^2}2-2\pi i\,(a+k)\,w+\Li(-e^w).
\end{equation}
Its critical points are logarithms of the roots of \eqref{eq:shape}, and at the two critical points that matter $\im V_k=\pm\Vol(z)$ (Lemma \ref{lem:crit}).

\begin{theorem}\label{thm:integrals}
Let $0<a<1$.
\begin{itemize}
\item[(i)] As $x\to0$ with $0\le\arg x\le\pi/3$,
\[
I(a/b)=\frac1{2\pi b}\Bigl(\frac{2\pi t\,(1+W_1)}{1+2W_1}\Bigr)^{1/2}e^{V_0(w_1)/t}\,\bigl(1+O(t)\bigr).
\]
\item[(ii)] There is $\varepsilon(a)>0$ such that, as $x\to0$ with $0\le\arg x\le\varepsilon(a)$,
\[
I\bigl((a-1)/b\bigr)=\frac1{2\pi b}\Bigl(\frac{2\pi t\,(1+W)}{1+2W}\Bigr)^{1/2}e^{V_{-1}(w_0)/t}\,\bigl(1+O(t)\bigr).
\]
\end{itemize}
In both parts $x$ is then in the range of Section \ref{sec:faddeev}. In (i) the square root is the principal one, and in (ii) it is the one whose product with $i$ has positive real part; $\Li(-e^w)$ is principal at $w_0$ and $w_1$. For real $x$ the integrals are those with Faddeev's function at real $b$ (Section \ref{sec:faddeev}), and $|e^{V_0(w_1)/t}|=e^{-\Vol(z)/|t|}$, $|e^{V_{-1}(w_0)/t}|=e^{\Vol(z)/|t|}$. The constants in the error terms are locally uniform in $a$.
\end{theorem}

\subsection{Even roots of unity and the volume rule}
For an even integer $X\ge2$ and $q_0=e^{2\pi i/X}$ we have $(-q_0;q_0)_n=0$ for $n\ge X/2$, so $F(z;q_0)$ is the finite sum $\sum_{n<X/2}z^nq_0^{n(n+1)/2}(-q_0;q_0)_n$, and it is the limit of $F(z;q)$ as $q\to q_0$ radially.

\begin{theorem}\label{thm:even}
Let $X\ge2$ be even, $x=1/X$, $q_0=e^{2\pi i/X}$ and $0<a<1$. With the integrals \eqref{eq:IJ} taken with Faddeev's function at real $b=X^{-1/2}$,
\[
\sum_{n<X/2}z^n\,q_0^{n(n+1)/2}\,(-q_0;q_0)_n=i\,P\,e^{-\pi ia}\Bigl[J(a/b)-I\bigl((a-1)/b\bigr)+z^X\,I(a/b)\Bigr].
\]
\end{theorem}

Let
\[
\Pi=(1+W)\,W^{1/2}\Bigl(\frac{\pi}{t\,(1+2W)}\Bigr)^{1/2}e^{(V_{-1}(w_0)+\pi^2/12)/t},\qquad\kappa=\frac{X\,\Vol(z)}{2\pi},
\]
with $W^{1/2}=e^{w_0/2}$ and principal roots. At $t=-2\pi i/X$ one has $|\Pi|=(X/2)^{1/2}\,|(1+W)/(1+2W)|^{1/2}\,e^{\kappa}$.

\begin{theorem}\label{thm:volume}
Let $0<a<1$. For even $X$,
\[
F(z;e^{2\pi i/X})=\Pi\,(1+\rho_1)+E_J+E_{\mathrm{dec}},
\]
where $|\rho_1|\le C(a)/X$, $|E_J|\le1/(2\sqrt2\,\sin\pi a)$ and $|E_{\mathrm{dec}}|=(X/2)^{1/2}\,(|W|/|1+2W|)^{1/2}\,e^{-\kappa}\,(1+\rho_2)$ with $|\rho_2|\le C'(a)/X$. Hence
\[
\lim_{X\to\infty,\ X\ \mathrm{even}}\frac1X\,\log\bigl|F(z;e^{2\pi i/X})\bigr|=\frac{\Vol(z)}{2\pi}.
\]
\end{theorem}

The constants $C(a)$, $C'(a)$ are locally bounded on $0<a<1$; the proofs do not control them as $a\to0$ or $a\to1$, where $\Vol(z)\to0$; numerically $C(a)$ grows like $1/a$ as $a\to0$ and stays bounded as $a\to1$ (Remark \ref{rem:uniform}). Bounds that are uniform in $z$, the odd orders, and the other roots of unity are planned for a later part; the corresponding notes are in the project repository.

\subsection{The classical points}

Besides $\psi_1,\psi_0,f_1,f_0$ we need four more of Ramanujan's fifth-order functions,
\begin{gather*}
\varphi_0(q)=\sum_{n\ge0}q^{n^2}(-q;q^2)_n,\qquad\varphi_1(q)=\sum_{n\ge0}q^{(n+1)^2}(-q;q^2)_n,\\
F_0(q)=\sum_{n\ge0}\frac{q^{2n^2}}{(q;q^2)_n},\qquad F_1(q)=\sum_{n\ge0}\frac{q^{2n^2+2n}}{(q;q^2)_{n+1}},
\end{gather*}
and the Mordell integral
\[
L(r,\alpha)=\int_0^\infty e^{-3\alpha v^2/2}\,\frac{\cosh((3r-2)\alpha v)+\cosh((3r-1)\alpha v)}{\cosh(3\alpha v/2)}\,dv\qquad(\re\alpha>0).
\]
Let $s_1=\sin\frac\pi5$, $s_2=\sin\frac{2\pi}5$ and $c_\pm=\bigl(\pi(5\pm\sqrt5)/(10t)\bigr)^{1/2}$ with principal roots, so that $c_+=(\pi/t)^{1/2}\frac2{\sqrt5}s_2$ and $c_-=(\pi/t)^{1/2}\frac2{\sqrt5}s_1$.

\begin{theorem}\label{thm:classical}
Let $x\in\HH$.
\begin{itemize}
\item[(i)] The state integrals at the four points that belong to $z=1$ and $z=q$ are
\begin{align*}
I(0)&=e^{-\pi i/4}\,\tfrac2{\sqrt5}\,s_2\;q^{-1/60}\,p^{1/30},&I(1/b)&=e^{-\pi i/4}\,\tfrac2{\sqrt5}\,s_1\;q^{-1/60}\,p^{19/30},\\
I(b)&=e^{-\pi i/4}\,\tfrac2{\sqrt5}\,s_1\;q^{-19/60}\,p^{1/30},&I(b+1/b)&=-e^{-\pi i/4}\,\tfrac2{\sqrt5}\,s_2\;q^{-19/60}\,p^{19/30}.
\end{align*}
\item[(ii)] With the kernel integrals $M_1=2i\,q^{11/60}\,P\,J(1/b)$ and $M_0=2i\,q^{29/60}\,P\,J(b+1/b)$, the formulas \eqref{eq:exact}, \eqref{eq:exactcheck} at $z=1$ and $z=q$ are
\begin{align*}
q^{11/60}f_1(q)&=M_1+2c_+\,p^{-1/120}\bigl(F_0(p)-1\bigr)-2c_-\,p^{71/120}F_1(p),\\
2q^{11/60}\psi_1(q)&=-M_1+2c_+\,p^{-1/120}\varphi_0(-p)+2c_-\,p^{-49/120}\varphi_1(-p),\\
q^{-1/60}f_0(q)&=M_0+2c_-\,p^{-1/120}\bigl(F_0(p)-1\bigr)+2c_+\,p^{71/120}F_1(p),\\
2q^{-1/60}\psi_0(q)&=-M_0+2c_-\,p^{-1/120}\varphi_0(-p)-2c_+\,p^{-49/120}\varphi_1(-p).
\end{align*}
\item[(iii)] The kernel integrals are Mordell integrals: $M_1=(60t/\pi)^{1/2}L(\tfrac25,10t)$ and $M_0=(60t/\pi)^{1/2}L(\tfrac15,10t)$.
\end{itemize}
\end{theorem}

With (iii) the four formulas of (ii) are the classical transformation laws of $f_1,\psi_1,f_0,\psi_0$ under $x\mapsto-1/x$: the state integrals have become the entries of the $S$-matrix of the Rogers--Ramanujan functions, the dual series are fifth-order functions of the nome $p$, and the kernel integral is the Mordell integral. The matrix of the coefficients is the one of Zwegers \cite[Propositions 4.10, 4.13]{Zw}, who states the laws for the completed vector-valued forms; laws with the integrals $L(r,\alpha)$ are in the survey of Gordon and McIntosh \cite{GM}, which we know through \cite{CDS}.

The status of the three parts is as follows. In Section \ref{sec:classical}, (i) and (ii) are proved given six identities of Rogers--Ramanujan type from Slater's list and the transformation of the Rogers--Ramanujan pair under $\tau\mapsto-1/\tau$; (iii) is proved given, in addition, relations between the fifth-order functions proved by Watson and the transformation law of the functions $\chi_0,\chi_1$ as quoted in \cite{CDS} from \cite{GM}. All three parts are also formalised in Lean (Section \ref{sec:comp}), and there none of these statements is assumed: the identities are proved, and (iii) is obtained by comparing (ii) with the laws of $f_0$, $f_1$, which are proved there by the method of Zwegers.

\begin{remark}\label{rem:minus}
At $z=-1$ ($a=\frac12$, $T=1$) formula \eqref{eq:exact} is $F(-1;q)=P\,[J(\frac1{2b})+I(\frac1{2b})\,p\,\cW(p^2;p)-I(-\frac1{2b})\,\cW(1;p)]$. There the kernel integral is the Borel sum of a divergent power series in $t$, and $F(-1;q)$ is not a modular form, a mock modular form or a false theta function; this is proved in the project repository and is planned for another part. It is not used here.
\end{remark}

\subsection{Plan of the paper}
Section \ref{sec:kernel}: the kernel integral as a one-sided sum plus a dual sum of state integrals, the three-term relation, and the proof of Theorem \ref{thm:exact}. Section \ref{sec:bilinear}: the Fourier transform of Faddeev's function and the proof of Theorem \ref{thm:bilinear}. Section \ref{sec:faddeev}: Faddeev's function near the real axis. Section \ref{sec:laplace}: the critical points and Laplace's method. Sections \ref{sec:dec} and \ref{sec:grow}: the two state integrals (Theorem \ref{thm:integrals}). Section \ref{sec:J}: the kernel integral at real $x$. Section \ref{sec:even}: Theorems \ref{thm:even} and \ref{thm:volume}. Section \ref{sec:classical}: Theorem \ref{thm:classical}. Section \ref{sec:comp}: the formalisation, the computations, and the concordance with the project repository.

\section{The kernel identity and the proof of Theorem \ref{thm:exact}}\label{sec:kernel}

In this section $x\in\HH$, and $\beta=\arg b\in(0,\pi/2)$. For a point $y$ we write
\[
\xi=y/b,\qquad v=e^{2\pi by}=e^{2\pi x\xi},\qquad\tv=e^{2\pi y/b}=e^{2\pi\xi},
\]
so that $\Phi_b(y)=(-q^{1/2}v;q)_\infty/(-p\,\tv;p^2)_\infty$, and $g_u(y)=e^{-\pi iy^2+2\pi uy}/\Phi_b(y)$ for the integrand of $I(u)$.

\subsection{Bounds, poles and convergence}

\begin{lemma}\label{lem:bounds}
\begin{itemize}
\item[(i)] $\Phi_b(y)\,\Phi_b(-y)=\Phi_b(0)^2\,e^{\pi iy^2}$ and $\Phi_b(0)^2=q^{1/24}p^{-1/12}$.
\item[(ii)] Where $|\tv|\le R$ and $|q^{1/2}v|\le r<1$: $|1/\Phi_b(y)|\le(-|p|R;|p|^2)_\infty/(r;|q|)_\infty$. Where $|1/v|\le R$ and $|p/\tv|\le r<1$: $|\Phi_b(-y)|\le(-|q|^{1/2}R;|q|)_\infty/(r;|p|^2)_\infty$.
\item[(iii)] The function $1/(1+\tv)$ has simple poles at $y_n=ib(n+\frac12)$, $n\in\Z$, with residue $-b/(2\pi)$. The poles of $1/\Phi_b$ are the points $-c_b-ibk-in/b$ with $k,n\ge0$, and the poles of $\Phi_b$ are the points $c_b+ibk+in/b$ with $k,n\ge0$; they are simple, and
\begin{align*}
\Res_{y=c_b+ibk+in/b}\ \Phi_b&=-\frac b{2\pi}\,\frac{(-1)^np^{n(n+1)}\,(q;q)_\infty}{(q;q)_k\,(p^2;p^2)_n\,(p^2;p^2)_\infty},\\
\Res_{y=-c_b-ibk-in/b}\ \frac1{\Phi_b}&=-\frac1{2\pi b}\,\frac{(-1)^kq^{k(k+1)/2}\,(p^2;p^2)_\infty}{(q;q)_k\,(p^2;p^2)_n\,(q;q)_\infty}.
\end{align*}
\end{itemize}
\end{lemma}

\begin{proof}
(i) By Jacobi's triple product, $(-q^{1/2}v;q)_\infty(-q^{1/2}/v;q)_\infty=\theta(v;q)/(q;q)_\infty$ with $\theta(v;q)=\sum_{n\in\Z}q^{n^2/2}v^n=\sum_ne^{\pi ixn^2+2\pi byn}$, and the transformation formula of the theta function gives $\theta(v;q)=(-ix)^{-1/2}e^{\pi iy^2}\theta(\tv;p^2)$. Hence $\Phi_b(y)\Phi_b(-y)=e^{\pi iy^2}(-ix)^{-1/2}(p^2;p^2)_\infty/(q;q)_\infty$, and $(q;q)_\infty/(p^2;p^2)_\infty=q^{-1/24}p^{1/12}\eta(x)/\eta(-1/x)=q^{-1/24}p^{1/12}(-ix)^{-1/2}$.

(ii) $|(-p\tv;p^2)_\infty|\le(-|p|R;|p|^2)_\infty$ and $|(-q^{1/2}v;q)_\infty|\ge(r;|q|)_\infty$; the second statement is the same for $\Phi_b(-y)=(-q^{1/2}/v;q)_\infty/(-p/\tv;p^2)_\infty$.

(iii) $1+\tv=0$ at $2\pi y/b=\pi i(2n+1)$, and the derivative of $1+\tv$ there is $-2\pi/b$. The denominator of $\Phi_b$ vanishes where $\tv=-p^{-2n-1}$ with $n\ge0$, that is at $y=ib(k+\frac12)+i(n+\frac12)/b$ with $k\in\Z$. There $-q^{1/2}v=q^{k+1}$, so the numerator is $(q^{k+1};q)_\infty$, which is $0$ for $k\le-1$ and $(q;q)_\infty/(q;q)_k$ for $k\ge0$. The factor $1+p^{2n+1}\tv$ of the denominator has the derivative $-2\pi/b$, and the other factors give $\prod_{j\ne n}(1-p^{2j-2n})=(-1)^np^{-n(n+1)}(p^2;p^2)_n(p^2;p^2)_\infty$. This is the first residue; the second is found in the same way, with the two products exchanged.
\end{proof}

Since $|e^{-\pi iy^2}|=\exp(\pi|y|^2\sin(2\arg y))$, the lemma gives two regions of Gaussian decay. In the left sector $\{\re(by)\le0,\ \re(y/b)\le0\}$, where $\arg y$ runs from $\pi/2+\beta$ to $3\pi/2-\beta$, we have $|v|,|\tv|\le1$, so $1/\Phi_b$ is bounded and $g_u=O(|e^{-\pi iy^2+2\pi uy}|)$. In the right sector $\{\re(by)\ge0,\ \re(y/b)\ge0\}$, where $\arg y$ runs from $-\pi/2+\beta$ to $\pi/2-\beta$, part (i) gives $1/\Phi_b(y)=e^{-\pi iy^2}\Phi_b(-y)/\Phi_b(0)^2$ with $\Phi_b(-y)$ bounded, so $g_u=O(|e^{-2\pi iy^2+2\pi uy}|)$. The left ray of $L$ has the direction $\pi-\delta$ and lies in the left sector, the right ray has the direction $-\delta$ and lies in the right sector, and $\sin(2\pi-2\delta)<0$, $\sin(-2\delta)<0$. So $I(u)$ and $J(u)$ converge absolutely for every $u\in\C$ (on $L$ the kernel $1/(1+\tv)$ is bounded, because $L$ passes between the poles $y_{-1}$ and $y_0$ and $|\tv|\to0,\infty$ at its ends). The poles of $1/\Phi_b$ lie below $L$, the poles $y_n$ with $n\ge0$ above $L$ and those with $n<0$ below; turning $L$ within $0<\delta<\pi/2-\beta$ crosses no pole and keeps both ends in directions of decay, so the integrals do not depend on $\delta$.

\subsection{The kernel integral as a one-sided sum and a dual sum}

\begin{proposition}\label{prop:A}
For every $u\in\C$, with both sums over $m$ absolutely convergent,
\begin{align}
J(u)&=-\frac iP\,e^{\pi iub}\,F(e^{2\pi iub};q)-\sum_{m\ge1}(-1)^m\,I(u-m/b),\label{eq:Aup}\\
J(u)&=+\frac i{2P}\,e^{-\pi iub}\,\check F(e^{-2\pi iub};q)+\sum_{m\ge0}(-1)^m\,I(u+m/b).\label{eq:Adown}
\end{align}
\end{proposition}

\begin{proof}
\emph{The upper route.} Choose $\varepsilon>0$ with $e^{2\pi|\re x|\varepsilon}|q|^{1/2}<1$, and let $L'$ be the path that comes down the line $\xi=\varepsilon+i\tau$ ($\tau$ from $+\infty$ to $0$) and continues along $b\varepsilon+e^{-i\delta}s$, $s\ge0$. On the half-strip $0\le\re\xi\le\varepsilon$, $\im\xi\ge0$ we have $|\tv|\le e^{2\pi\varepsilon}$ and $|q^{1/2}v|\le e^{2\pi|\re x|\varepsilon}|q|^{1/2}<1$, so Lemma \ref{lem:bounds} (ii) bounds $1/\Phi_b$ there, as in the left sector. Close the region between the left ray of $L$ and $L'$ by the segment $\im\xi=N$, $N$ a positive integer. On that segment $\tv=e^{2\pi\re\xi}>0$, so $|1/(1+\tv)|\le1$, and $\arg y$ stays in $[\pi/2+\beta-o(1),\pi-\delta]$, so $|g_u|\le Ce^{-cN^2}$. Between the two right rays there is no pole, and the decay is Gaussian. The poles enclosed are the $y_n$ with $n\ge0$, and
\[
J(u)=2\pi i\sum_{n\ge0}\Res_{y=y_n}\frac{g_u}{1+\tv}+\int_{L'}\frac{g_u}{1+\tv}\,dy .
\]
At $y_n$ we have $\tv=-1$ and $v=q^{n+1/2}$, so $1/\Phi_b(y_n)=(p;p^2)_\infty(-q;q)_n/(-q;q)_\infty$, and $e^{-\pi iy_n^2+2\pi uy_n}=q^{(n+1/2)^2/2}e^{2\pi iub(n+1/2)}$. With the residue $-b/(2\pi)$ of the kernel and $(n+\frac12)^2/2=n(n+1)/2+\frac18$, the sum of the residues times $2\pi i$ is
\[
-ib\,q^{1/8}e^{\pi iub}\,\frac{(p;p^2)_\infty}{(-q;q)_\infty}\sum_{n\ge0}q^{n(n+1)/2}e^{2\pi iubn}(-q;q)_n=-\frac iP\,e^{\pi iub}\,F(e^{2\pi iub};q).
\]
On $L'$ we have $\re\xi\ge\varepsilon$, so $1/(1+\tv)=\sum_{m\ge1}(-1)^{m-1}\tv^{-m}$ with $\sum_m|\tv|^{-m}\le1/(e^{2\pi\varepsilon}-1)$. Since $\int_{L'}|g_u|\,|dy|<\infty$, dominated convergence gives $\int_{L'}g_u/(1+\tv)=\sum_{m\ge1}(-1)^{m-1}\int_{L'}g_u\tv^{-m}$, and the series converges absolutely. Finally $g_u\tv^{-m}=g_{u-m/b}$ has no pole between $L'$ and $L$, and the same bounds move the contour back: $\int_{L'}g_{u-m/b}=I(u-m/b)$. This is \eqref{eq:Aup}.

\emph{The lower route} is the mirror image. Choose $0<\varepsilon<\im x/(2|x|^2)$, so that the half-strip $-\varepsilon\le\re\xi\le0$, $\im\xi\le0$ contains no pole of $1/\Phi_b$ (these have $\re\xi\le-\im x/(2|x|^2)$), and $|p/\tv|\le|p|e^{2\pi\varepsilon}<1$, $|1/v|\le e^{2\pi|\re x|\varepsilon}$ there; Lemma \ref{lem:bounds} (i), (ii) apply in the half-strip and in the right sector. Let $L''$ run along $-b\varepsilon+e^{i(\pi-\delta)}s$ from $s=\infty$ to $0$ and then down the line $\xi=-\varepsilon-i\tau$, $\tau\ge0$. On the closing segments $\im\xi=-N$ again $\tv>0$. The contour is moved clockwise, so $J(u)=-2\pi i\sum_{n<0}\Res_{y_n}+\int_{L''}g_u/(1+\tv)$. At $y=-ib(j+\frac12)$, $j\ge0$, we have $v=q^{-j-1/2}$ and $(-q^{-j};q)_\infty=2\,q^{-j(j+1)/2}(-q;q)_j(-q;q)_\infty$, which gives the terms $q^{j^2+j}/(-q;q)_j$ of $\check F$ and the factor $\frac12$. On $L''$, $|\tv|\le e^{-2\pi\varepsilon}$ and $1/(1+\tv)=\sum_{m\ge0}(-1)^m\tv^m$. This is \eqref{eq:Adown}.
\end{proof}

Subtracting the two formulas shows that neither one-sided sum alone is the integral: the two sums of residues add up to the bilateral sum $\sum_{m\in\Z}(-1)^mI(u+m/b)$, that is
\begin{equation}\label{eq:bilateral}
F(z;q)+\frac{\check F(1/z;q)}{2z}=i\,P\,e^{-\pi ia}\sum_{m\in\Z}(-1)^m\,I\bigl((a+m)/b\bigr).
\end{equation}

\subsection{The three-term relation and the dual sums}

\begin{proposition}\label{prop:rec}
For every $u\in\C$,
\[
I(u)=p^{-1}e^{2\pi iu/b}\bigl[I(u+1/b)+p^{-1}I(u+2/b)\bigr],\qquad
I(u)=q^{1/2}e^{2\pi iub}\bigl[I(u+b)+q^{1/2}I(u+2b)\bigr].
\]
\end{proposition}

\begin{proof}
From $\Phi_b(y+i/b)=\Phi_b(y)/(1+p^{-1}\tv)$ one gets $g_u(y+i/b)=p^{-1}e^{2\pi iu/b}\,\tv\,(1+p^{-1}\tv)\,g_u(y)$. There is no pole of $g_u$ between $L$ and $L+i/b$, and the decay is Gaussian in the strip between them, so $\int_Lg_u(y+i/b)\,dy=I(u)$; and $\tv^mg_u=g_{u+m/b}$. The second relation follows in the same way from $\Phi_b(y+ib)=\Phi_b(y)/(1+q^{1/2}v)$.
\end{proof}

\begin{proposition}\label{prop:dual}
For every $u\in\C$, with $T=p\,e^{2\pi iu/b}$,
\begin{align}
\sum_{m\ge1}(-1)^m\,I(u-m/b)&=I(u)\,\bigl[\cW(T/p^2;p)-1\bigr]-\frac Tp\,I(u+1/b)\,\cW(T;p),\label{eq:dual1}\\
\sum_{m\ge0}(-1)^m\,I(u+m/b)&=I(u)\,\cG_0(T;p)-I(u+1/b)\,\cG_1(T;p).\label{eq:dual2}
\end{align}
\end{proposition}

\begin{proof}
Put $a_m=I(u-m/b)$, $m\in\Z$. Proposition \ref{prop:rec} at $u-m/b$, where $e^{2\pi i(u-m/b)/b}=(T/p)\,p^{2m}$, reads
\[
a_m=T\,p^{2m-2}\,a_{m-1}+T\,p^{2m-3}\,a_{m-2}\qquad(m\in\Z).
\]
By Proposition \ref{prop:A}, $\sum_{m\ge1}|a_m|<\infty$, so $\widetilde A(\lambda)=a_0+\sum_{m\ge1}a_m\lambda^m$ is continuous on $|\lambda|\le1$, and the recursion gives
\[
\widetilde A(\lambda)=T\lambda\,(1+p\lambda)\,\widetilde A(p^2\lambda)+a_0+T\,p^{-1}\lambda\,a_{-1}.
\]
Iterating (the remainder $T^K\lambda^Kp^{K(K-1)}(-p\lambda;p^2)_K\widetilde A(p^{2K}\lambda)$ tends to $0$, because $\widetilde A$ is bounded on the disc):
\[
\widetilde A(\lambda)=\sum_{k\ge0}T^k\lambda^kp^{k(k-1)}\,(-p\lambda;p^2)_k\,\bigl[a_0+T\,p^{2k-1}\lambda\,a_{-1}\bigr].
\]
At $\lambda=-1$ this is $a_0\,\cW(T/p^2;p)-(T/p)\,a_{-1}\,\cW(T;p)$, which is \eqref{eq:dual1}. For \eqref{eq:dual2} put $b_j=I(u+j/b)=a_{-j}$, with $\sum_{j\ge0}|b_j|<\infty$ again by Proposition \ref{prop:A}. The recursion, solved for the highest index, is $b_j=-p\,b_{j-1}+T^{-1}p^{2j-1}b_{j-2}$, so $B(\lambda)=\sum_{j\ge0}b_j\lambda^j$ satisfies
\[
B(\lambda)=b_0+\frac{b_1\lambda}{1+p\lambda}+\frac{T^{-1}p^3\lambda^2}{1+p\lambda}\,B(p^2\lambda),
\]
and the iteration at $\lambda=-1$ gives $b_0\,\cG_0(T;p)-b_1\,\cG_1(T;p)$.
\end{proof}

\subsection{Proof of Theorem \ref{thm:exact}}
Let $u=a/b$, so that $e^{2\pi iub}=z$, $e^{\pi iub}=e^{\pi ia}$ and $p\,e^{2\pi iu/b}=T$. Put $u'=u-1/b=(a-1)/b$; then $p\,e^{2\pi iu'/b}=p^2T$, and
\[
\sum_{m\ge1}(-1)^mI(u-m/b)=-I(u')-\sum_{m\ge1}(-1)^mI(u'-m/b)=-I(u')\,\cW(T;p)+p\,T\,I(u)\,\cW(p^2T;p)
\]
by \eqref{eq:dual1} at $u'$. Inserting this into \eqref{eq:Aup} and solving for $F$ gives \eqref{eq:exact}. Formula \eqref{eq:exactcheck} is \eqref{eq:Adown} with \eqref{eq:dual2}, solved for $\check F$. \qed

\begin{remark}\label{rem:forms}
Using \eqref{eq:dual1} at $u$ itself gives another form, $F(z;q)=iPe^{-\pi ia}[J(a/b)+I(a/b)(\cW(T/p^2;p)-1)-(T/p)I((a+1)/b)\cW(T;p)]$. It is \eqref{eq:exact} with $a+1$ in place of $a$, rewritten with $J(u)+J(u+1/b)=I(u)$ (the two kernels add up to $1$).
\end{remark}

\section{The state integral as a bilinear form: proof of Theorem \ref{thm:bilinear}}\label{sec:bilinear}

The integral $I(u)$ cannot be evaluated by closing the contour in either half-plane (Remark \ref{rem:noclose}). We evaluate a companion integral by residues and reach $I(u)$ from it by Fourier transforms. Throughout, $x\in\HH$.

\subsection{A closing lemma}
Let $C$ be the contour from $\infty\cdot e^{i(\pi-\delta)}$ through $0$ to $\infty\cdot e^{i\delta}$.

\begin{lemma}\label{lem:closing}
Let either $A=\frac12$ and $\lambda\in\C$, or $A=0$ and $\lambda=i\varrho$ with $\im(\varrho e^{-i\delta})<0$ and $\re(\varrho b)>0$. Then
\[
\int_C\Phi_b(y)\,e^{-A\pi iy^2+2\pi\lambda y}\,dy=2\pi i\sum_{n\ge0}\sum_{k\ge0}\Res_{y=c_b+ibk+in/b}\ \Phi_b(y)\,e^{-A\pi iy^2+2\pi\lambda y},
\]
the sum being taken first over $k$ and then over $n$.
\end{lemma}

\begin{proof}
In the variable $\xi=\sigma+i\tau$ the poles are at $\sigma=(n+\frac12)\im x/|x|^2$, $\tau=k+\frac12+(n+\frac12)\re x/|x|^2$. Close $C$ by the vertical line $\sigma=\sigma_N:=N\,\im x/|x|^2$, which runs between the columns $n=N-1$ and $n=N$ of poles, and by a horizontal line $\tau=\tau_0+K$, with an integer $K$ and $\tau_0$ fixed so that the line meets no pole with $n<N$. We use three bounds.
\begin{itemize}
\item On $\sigma=\sigma_N$ we have $|\tv|=|p|^{-2N}$, and $|(-p\tv;p^2)_\infty|\ge\prod_j\bigl|1-|p|^{2j+1-2N}\bigr|=|p|^{-N^2}(|p|;|p|^2)_N(|p|;|p|^2)_\infty$. So $|1/(-p\tv;p^2)_\infty|\le C|p|^{N^2}=C\exp(-\pi\sigma_N^2|x|^2/\im x)$ on the whole line.
\item For all $y$: $|(-q^{1/2}v;q)_\infty|\le C\exp\bigl(\pi(\sigma\re x-\tau\im x)_+^2/\im x\bigr)$, by the triple product in the form $(-ar^{1/2};r)_\infty\le C_r\exp((\log a)^2/(2\log(1/r)))$ for $a\ge1$, $0<r<1$.
\item $|e^{-A\pi iy^2}|=\exp\bigl(A\pi\,[\im x\,(\sigma^2-\tau^2)+2\sigma\tau\re x]\bigr)$.
\end{itemize}
Add the exponents on the vertical line, with $\tau^*=\sigma_N\re x/\im x$. For $\tau\ge\tau^*$ the total is at most $-\pi(1-A)\,\sigma_N^2|x|^2/\im x-\pi A\,\im x\,(\tau-\tau^*)^2$. For $\tau\le\tau^*$, down to the point where the line meets $C$, it is $-\pi(1-A)\im(y^2)$; there $\arg y\in[\delta,\pi/2-\beta]$, and $\im(y^2)=\im(x\xi^2)$ is concave in $\tau$, so its minimum is taken at an end of the segment, and the total is at most $-c\,\sigma_N^2$ with $c=\pi(1-A)\min\bigl(|x|^2/\im x,\ |x|\sin2\delta/\cos^2(\delta-\beta)\bigr)$. The linear factor $e^{2\pi\lambda y}$ costs $e^{O(\sigma_N+|\tau|)}$ for $A=\frac12$; for $A=0$ it is bounded by $e^{O(\sigma_N)}$ and supplies the decay $e^{-2\pi\tau\re(\varrho b)}$ as $\tau\to\infty$. So the integral over the vertical line tends to $0$ as $N\to\infty$. On the horizontal line, with $N$ fixed, $1/(-p\tv;p^2)_\infty$ is bounded, because it is periodic under $\xi\to\xi+i$; $|v|$ is bounded; and the integrand is $O(e^{-cK^2})$ for $A=\frac12$ and $O(e^{-cK})$ for $A=0$. Let $K\to\infty$ and then $N\to\infty$.
\end{proof}

\begin{lemma}\label{lem:fourier}
\begin{itemize}
\item[(i)] For every $\lambda\in\C$,
\begin{align*}
I_{1/2}(\lambda)&:=\int_C\Phi_b(y)\,e^{-\pi iy^2/2+2\pi\lambda y}\,dy\\
&=-ib\,\frac{(q;q)_\infty}{(p^2;p^2)_\infty}\,e^{-\pi ic_b^2/2+2\pi\lambda c_b}\sum_{k,n\ge0}(-1)^{kn}\,\frac{Y^kq^{k^2/4}}{(q;q)_k}\,\frac{\widetilde Y^np^{n^2/2}}{(p^2;p^2)_n},
\end{align*}
with $Y=i\,e^{2\pi i\lambda b}q^{1/4}$ and $\widetilde Y=-i\,e^{2\pi i\lambda/b}p^{1/2}$.
\item[(ii)] On the half-plane $\mathcal H=\{\varrho:\ \im(\varrho e^{-i\delta})<0\}$,
\begin{align*}
\int_C\Phi_b(y)\,e^{2\pi i\varrho y}\,dy&=-ib\,\frac{(q;q)_\infty}{(p^2;p^2)_\infty}\,\frac{e^{2\pi ic_b\varrho}}{\Phi_b(-\varrho-c_b)},\\
\int_L\frac{e^{2\pi i\varrho y}}{\Phi_b(y)}\,dy&=\frac ib\,\frac{(p^2;p^2)_\infty}{(q;q)_\infty}\,e^{-2\pi ic_b\varrho}\,\Phi_b(\varrho+c_b).
\end{align*}
\end{itemize}
\end{lemma}

\begin{proof}
(i) By Lemma \ref{lem:closing} with $A=\frac12$ and the residues of Lemma \ref{lem:bounds} (iii). At $y=c_b+i(bk+n/b)$,
\[
-\frac{\pi i}2\,y^2=-\frac{\pi i}2\,c_b^2+\frac{\pi i}2\Bigl(xk+k+n+\frac nx\Bigr)+\frac{\pi i}2\Bigl(xk^2+2kn+\frac{n^2}x\Bigr),
\]
so $e^{-\pi iy^2/2}=e^{-\pi ic_b^2/2}\,(-1)^{kn}\,q^{k^2/4}(iq^{1/4})^k\,p^{-n^2/2}(ip^{-1/2})^n$, and $e^{2\pi\lambda y}=e^{2\pi\lambda c_b}e^{2\pi i\lambda bk}e^{2\pi i\lambda n/b}$. With the factor $(-1)^np^{n(n+1)}$ of the residue the powers of $p$ combine to $p^{n^2/2}\,(-i\,e^{2\pi i\lambda/b}p^{1/2})^n$.

(ii) For $\re(\varrho b)>0$, Lemma \ref{lem:closing} with $A=0$ gives
\[
-ib\,\frac{(q;q)_\infty}{(p^2;p^2)_\infty}\,e^{2\pi ic_b\varrho}\sum_{k\ge0}\frac{e^{-2\pi\varrho bk}}{(q;q)_k}\sum_{n\ge0}\frac{(-1)^np^{n(n+1)}e^{-2\pi\varrho n/b}}{(p^2;p^2)_n},
\]
and by Euler's two series the double sum is $(p^2e^{-2\pi\varrho/b};p^2)_\infty/(e^{-2\pi\varrho b};q)_\infty$. This is $1/\Phi_b(-\varrho-c_b)$, because $e^{-2\pi bc_b}=-q^{-1/2}$ and $e^{-2\pi c_b/b}=-p$. Both sides are analytic in $\varrho$ on $\mathcal H$, where the integral converges (on the left ray of $C$ the function $\Phi_b$ is bounded, on the right ray it decays like a Gaussian by Lemma \ref{lem:bounds} (i)), so the formula holds on $\mathcal H$. The second formula is proved in the same way with the roles of the two products exchanged: the contour $L$ is closed downwards by the lines $\re(by)=N\im x$, which run between the columns of poles of $1/\Phi_b$ and on which $|1/(-q^{1/2}v;q)_\infty|\le C|q|^{N^2/2}$; the residues are those of Lemma \ref{lem:bounds} (iii), the contour is traversed clockwise, and for $\re(\varrho/b)<0$ the sum is
\[
\sum_{k\ge0}\frac{(-1)^kq^{k(k+1)/2}e^{2\pi\varrho bk}}{(q;q)_k}\ \sum_{n\ge0}\frac{e^{2\pi\varrho n/b}}{(p^2;p^2)_n}=\frac{(qe^{2\pi\varrho b};q)_\infty}{(e^{2\pi\varrho/b};p^2)_\infty}=\Phi_b(\varrho+c_b),
\]
because $e^{2\pi bc_b}=-q^{1/2}$ and $e^{2\pi c_b/b}=-p^{-1}$.
\end{proof}

The formulas of (ii) are the Fourier transformation formulas (30), (31) of Faddeev, Kashaev and Volkov \cite[\S6.4]{FKV} (also \cite[(56), (57)]{AK}), who take $b$ in the first quadrant and integrate over $\R$; their constants $e^{\mp i\pi(1-4c_b^2)/12}$ equal $-ib\,(q;q)_\infty/(p^2;p^2)_\infty$ and $(i/b)\,(p^2;p^2)_\infty/(q;q)_\infty$, and our contours are deformations of the kind described in \cite[(25)]{FKV}. The derivation there is by the residue method and is brief; the proof above is included so that the statement on the contours $C$ and $L$ and for complex $b$ is covered.

\begin{remark}\label{rem:noclose}
The estimate in the proof of Lemma \ref{lem:closing} needs $A<1$ for $\Phi_b\,e^{-A\pi iy^2}$. By Lemma \ref{lem:bounds} (i), $I(u)$ is an integral of $\Phi_b(-y)\,e^{-2\pi iy^2}$, that is $A=2$, and its contour cannot be closed.
\end{remark}

\subsection{Two Gaussian linearisations}
Let $\Sigma_\eta=\{e^{i\delta}(\rho-i\eta):\rho\in\R\}$ with $\eta>0$, and for $\lambda\in\C$ let
\[
K(\lambda)=\int\Phi_b(y)\,e^{\pi iy^2+2\pi\lambda y}\,dy
\]
over a line of direction $e^{i\delta}$ below all poles of $\Phi_b$. Its left end has the direction $\pi+\delta$ in the left sector, where $\Phi_b$ is bounded, and its right end the direction $\delta$, where $\Phi_b(y)e^{\pi iy^2}=O(|e^{2\pi iy^2}|)$; both are directions of Gaussian decay, and $K(\lambda)$ does not depend on the line.

\begin{lemma}\label{lem:gauss}
For every $u\in\C$ and every $\lambda\in\C$,
\begin{align*}
I(u)&=e^{-\pi i/4}\,\frac ib\,\frac{(p^2;p^2)_\infty}{(q;q)_\infty}\;e^{\pi i(iu-c_b)^2+2\pi ic_b^2}\;K(-u-2ic_b),\\
I_{1/2}(\lambda)&=\sqrt2\,e^{-\pi i/4}\,(-ib)\,\frac{(q;q)_\infty}{(p^2;p^2)_\infty}\,\Phi_b(0)^{-2}\;e^{2\pi i(i\lambda-c_b)^2-2\pi ic_b^2}\;K(-2\lambda-ic_b).
\end{align*}
\end{lemma}

\begin{proof}
For all $y$, $e^{-\pi iy^2}=e^{-\pi i/4}\int_{\Sigma_\eta}e^{\pi i\mu^2+2\pi i\mu y}\,d\mu$. Insert this into $I(u)$. For $\mu\in\Sigma_\eta$ and $y=re^{-i\delta}\in L$ we have $|e^{2\pi i(\mu-iu)y}|=e^{2\pi r(\eta+\re(ue^{-i\delta}))}$, independently of $\rho$; $|e^{\pi i\mu^2}|\le Ce^{-\pi\sin2\delta\,\rho^2+2\pi\eta|\rho|}$; and $|1/\Phi_b|$ is bounded on the left ray of $L$ and $O(e^{-\pi\sin2\delta\,r^2})$ on the right ray. For $\eta>-\re(ue^{-i\delta})$ the double integral converges absolutely, and $\mu-iu\in\mathcal H$. By Fubini's theorem and Lemma \ref{lem:fourier} (ii),
\[
I(u)=e^{-\pi i/4}\int_{\Sigma_\eta}e^{\pi i\mu^2}\,\frac ib\,\frac{(p^2;p^2)_\infty}{(q;q)_\infty}\,e^{-2\pi ic_b(\mu-iu)}\,\Phi_b(\mu-iu+c_b)\,d\mu,
\]
and the substitution $y=\mu-iu+c_b$ gives the first formula: the exponent $\pi i\mu^2-2\pi ic_b(\mu-iu)$ becomes $\pi iy^2+2\pi y(-u-2ic_b)+\pi i(iu-c_b)^2+2\pi ic_b^2$, and the line $\Sigma_\eta-iu+c_b$ lies below the poles of $\Phi_b$ when $\eta$ is large.

For all $s$, $e^{-\pi is^2/2}=\sqrt2\,e^{-\pi i/4}\int_{\Sigma_\eta}e^{2\pi i\mu^2+2\pi i\mu s}\,d\mu$. Insert this into $I_{1/2}(\lambda)$. On the left ray of $C$ the factor $|e^{2\pi i(\mu-i\lambda)s}|$ decays, independently of $\rho$, when $\eta$ is large; on the right ray $s=re^{i\delta}$ the three Gaussian exponents add up to $-\pi\sin2\delta\,[\rho^2+(|\rho|-r)^2]$ plus linear terms. Again Fubini's theorem applies, and Lemma \ref{lem:fourier} (ii) with $1/\Phi_b(-\varrho-c_b)=\Phi_b(\varrho+c_b)\,e^{-\pi i(\varrho+c_b)^2}/\Phi_b(0)^2$ (Lemma \ref{lem:bounds} (i)) and the substitution $y=\mu-i\lambda+c_b$ gives the second formula.
\end{proof}

\subsection{Proof of Theorem \ref{thm:bilinear}}
The two integrals $K$ in Lemma \ref{lem:gauss} coincide for $\lambda=u/2+ic_b/2$. Dividing the two formulas, the exponentials combine to
\[
\pi i(iu-c_b)^2+2\pi ic_b^2-2\pi i(i\lambda-c_b)^2+2\pi ic_b^2=-\frac{\pi i}2\,u^2-\pi uc_b+\frac{\pi i}2\,c_b^2,
\]
and with Lemma \ref{lem:fourier} (i), where $2\pi\lambda c_b=\pi uc_b+\pi ic_b^2$,
\[
I(u)=\frac i{\sqrt2\,b}\;\frac{(p^2;p^2)_\infty}{(q;q)_\infty}\;\Phi_b(0)^2\,e^{\pi ic_b^2}\;e^{-\pi iu^2/2}\sum_{k,n\ge0}(-1)^{kn}\,\frac{Y^kq^{k^2/4}}{(q;q)_k}\,\frac{\widetilde Y^np^{n^2/2}}{(p^2;p^2)_n}.
\]
For $\lambda=u/2+ic_b/2$ we have $e^{2\pi i\lambda b}=-i\,q^{-1/4}e^{\pi iub}$ and $e^{2\pi i\lambda/b}=-i\,p^{1/2}e^{\pi iu/b}$, so $Y=e^{\pi iub}$ and $\widetilde Y=-p\,e^{\pi iu/b}$, and the double sum is $D(u)$. Finally $(p^2;p^2)_\infty/(q;q)_\infty=q^{1/24}p^{-1/12}e^{-\pi i/4}b$ (the transformation of $\eta$; $\sqrt{-ix}=e^{-\pi i/4}b$), $\Phi_b(0)^2=q^{1/24}p^{-1/12}$ and $e^{\pi ic_b^2}=e^{-\pi i(x+2+1/x)/4}=-i\,q^{-1/8}p^{1/4}$, so the constant is $2^{-1/2}e^{-\pi i/4}q^{-1/24}p^{1/12}=c$. The form with $H$ is \eqref{eq:D} at $u=a/b$, split by the parity of $k$: the sum over $n$ is $H((-1)^{k+1}\tilde\zeta p;p^2)$. \qed

\section{Faddeev's function near the real axis}\label{sec:faddeev}

From here on $x$ may be real. We say that $x$ is \emph{in the range} if $0\le\arg x\le\pi/3$ and $\re(1/x)\ge\frac32$. The range contains the real $x$ with $0<x\le\frac23$, all $x$ of the sector with $|x|\le\frac13$, and for every integer $X\ge2$ the points $1/X+i\epsilon$ with small $\epsilon\ge0$. Constants called $C$, $c$ do not depend on $x$ in the range unless this is said.

\subsection{Faddeev's integral}
For $\re b>0$ and $|\im y|<\re(b+1/b)/2$ let
\begin{equation}\label{eq:Fint}
\Phi_b(y)=\exp\Bigl(\int_{\R+i0}\frac{e^{-2iy\xi}}{4\,\sinh(b\xi)\,\sinh(\xi/b)}\,\frac{d\xi}\xi\Bigr),
\end{equation}
the contour passing above the pole at $0$. This is the definition (15) of \cite{FKV} and (42) of \cite{AK}, with the same argument and the same contour. The statements of the next lemma are printed there (\cite[(16), (18), (21)]{FKV}, \cite[(44), (47), (49)]{AK}); the short proofs are included because the later estimates start from them.

\begin{lemma}\label{lem:Fad}
\begin{itemize}
\item[(i)] For $\im b^2>0$ the function \eqref{eq:Fint} is the quotient of products \eqref{eq:Phi}.
\item[(ii)] \eqref{eq:Fint} is analytic in $b$ on $\re b>0$. For all such $b$ it continues to a meromorphic function of $y$ with
\begin{gather*}
\Phi_b(y+ib)=\frac{\Phi_b(y)}{1+q^{1/2}e^{2\pi by}},\qquad\Phi_b(y+i/b)=\frac{\Phi_b(y)}{1+p^{-1}e^{2\pi y/b}},\\
\Phi_b(y)\,\Phi_b(-y)=e^{-t/24+\pi^2/(6t)}\,e^{\pi iy^2},
\end{gather*}
where $q^{1/2}=e^{\pi ib^2}$ and $p^{-1}=e^{\pi i/b^2}$. Its poles are among the points $c_b+ibk+in/b$ and its zeros among the points $-c_b-ibk-in/b$, $k,n\ge0$.
\item[(iii)] For real $b>0$ and real $y$: $|\Phi_b(y)|=1$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) Let $\Psi$ be the function \eqref{eq:Fint} and $\im b^2>0$. The exponents of $\Psi(y-ib/2)$ and $\Psi(y+ib/2)$ differ by $-\int_{\R+i0}e^{-2iy\xi}/(2\xi\sinh(\xi/b))\,d\xi$, which is $\log(1+e^{2\pi by})$ by the Fourier integral
\begin{equation}\label{eq:Fourier0}
\int_{\R+i0}\frac{e^{-iu\sigma}}{2\sigma\,\sinh\pi\sigma}\,d\sigma=-\log(1+e^u)\qquad(|\im u|<\pi).
\end{equation}
(Both sides of \eqref{eq:Fourier0} tend to $0$ as $\re u\to-\infty$ and have the same derivative: the principal value of $\int e^{-iu\sigma}/\sinh(\pi\sigma)\,d\sigma$ is $-i\tanh(u/2)$, and passing above the pole at $0$ adds $-\pi i$ times the residue $1/\pi$, so $\int_{\R+i0}e^{-iu\sigma}/\sinh(\pi\sigma)\,d\sigma=-i(1+\tanh(u/2))$, and $-\frac i2$ times this is $-e^u/(1+e^u)$.) The integral is symmetric under $b\to1/b$, so the same holds with $1/b$. Hence $\Psi(y-ib^{\pm1}/2)=(1+e^{2\pi b^{\pm1}y})\,\Psi(y+ib^{\pm1}/2)$. The quotient of products satisfies the same two equations (see the proof of Proposition \ref{prop:rec}), and it has no zero and no pole in the strip $|\im y|<\re(b+1/b)/2$ (Lemma \ref{lem:bounds} (iii)). So the quotient $R$ of $\Psi$ by it is analytic and without zeros in the strip and satisfies $R(y+ib)=R(y)$, $R(y+i/b)=R(y)$ wherever both points lie in the strip. The strip is higher than $\re b$ and than $\re(1/b)$, so $R$ extends to an entire function with the periods $ib$ and $i/b$; these are independent over $\R$ because $b^2$ is not real, so $R$ is constant. As $y\to-\infty$ on the real line the products tend to $1$, and so does $\Psi$ (move the contour to $\im\xi=c$ with a small $c>0$; there $|e^{-2iy\xi}|=e^{2cy}$). So $R=1$.

(ii) The integral is analytic in $b$. The two functional equations hold for $\Psi$ by the computation in (i), for all $\re b>0$, and they continue $\Phi_b$ to a meromorphic function of $y$ with poles and zeros in the stated sets. For the inversion relation, both sides are analytic in $b$ and agree for $\im b^2>0$ by Lemma \ref{lem:bounds} (i), since $q^{1/24}p^{-1/12}=e^{-t/24+\pi^2/(6t)}$.

(iii) Let $f(\xi)$ be the integrand of \eqref{eq:Fint}, with the factor $1/\xi$. For real $b$ and $y$, $\overline{f(\xi)}=-f(-\bar\xi)$. The map $\xi\mapsto-\bar\xi$ sends the contour $\R+i0$ to itself with the orientation reversed, so the conjugate of the integral is minus the integral: $\log\Phi_b(y)$ is purely imaginary.
\end{proof}

For real $x>0$ the integrals $I(u)$, $J(u)$ of \eqref{eq:IJ} are defined with the function of Lemma \ref{lem:Fad}; that they converge is shown in Lemma \ref{lem:realconv}.

\subsection{The variable \texorpdfstring{$w$}{w}}
Let $w=2\pi by$. Substituting $\xi=\pi b\sigma$ in \eqref{eq:Fint} and turning the contour back to the real line (no pole is crossed, because $|\arg b|\le\pi/6$) gives, for $x$ in the range,
\begin{equation}\label{eq:Lambda}
\Lambda(w):=\log\Phi_b\Bigl(\frac w{2\pi b}\Bigr)=\int_{\R+i0}\frac{e^{-iw\sigma}}{4\sigma\,\sinh(\pi\sigma)\,\sinh(\pi x\sigma)}\,d\sigma\qquad(|\im w|<\pi(1+\re x)).
\end{equation}
In this variable $e^{2\pi by}=e^w$ and $e^{2\pi y/b}=e^{w/x}$; the second functional equation shifts $w$ by $2\pi i$, and the inversion relation reads
\begin{equation}\label{eq:inv}
\Lambda(w)+\Lambda(-w)=-\frac t{24}+\frac{\pi^2}{6t}+\frac{w^2}{2t}.
\end{equation}
We write $\Phi_b(w)$ for $\Phi_b$ at the point $y=w/(2\pi b)$ when no confusion can arise. For $u=a'/b$,
\begin{equation}\label{eq:Iw}
I(a'/b)=\frac1{2\pi b}\int\frac{e^{Q(w)/t}}{\Phi_b(w)}\,dw,\qquad Q(w)=-\frac{w^2}2-2\pi ia'w,
\end{equation}
over the image of $L$, because $-\pi iy^2=-w^2/(2t)$ and $2\pi uy=-2\pi ia'w/t$.

The dilogarithm $\Li(-e^w)$ is taken as follows. In the closed strip $|\im w|\le\pi$ it is the principal value, with boundary values from inside the strip. For $\re w\le0$ it is the sum of the power series $\sum_{n\ge1}(-e^w)^n/n^2$, which is $2\pi i$-periodic and bounded by $\pi^2/6$. For $\re w\ge0$ we put
\begin{equation}\label{eq:Lright}
\mathcal L(w)=-\frac{\pi^2}6-\frac{w^2}2-\sum_{n\ge1}\frac{(-e^{-w})^n}{n^2}.
\end{equation}
In the strip all three agree where they are defined, by the inversion formula of the dilogarithm.

For a fixed argument the expansion of $\Lambda(w)$ in powers of $t$ is \cite[Proposition 6]{AK}, and an estimate that is uniform in a closed substrip $|\im w|\le\pi-\varepsilon_1$ and in $\re x>0$ is \cite[Corollary 1.4]{GK2}; part (ii) of the next lemma is its first case. The contours of Sections \ref{sec:dec} and \ref{sec:grow} run along the edge of the strip and outside it, so we need parts (i) and (iii) and Lemma \ref{lem:outside} as well, and we prove all of them.

\begin{lemma}\label{lem:strip}
Let $x$ be in the range.
\begin{itemize}
\item[(i)] For $\re w\le0$ and $|\im w|\le\pi$: $\bigl|\Lambda(w)+\Li(-e^w)/t\bigr|\le C_1\,e^{\re w/2}$.
\item[(ii)] Let $0<\varepsilon_1<\pi$. For $|\im w|\le\pi-\varepsilon_1$ and every $\re w$: $\Lambda(w)=-\Li(-e^w)/t+O(|t|)$, with a constant that depends on $\varepsilon_1$ only.
\item[(iii)] In the closed strip $|\im w|\le\pi$, for every $\re w$: $1/|\Phi_b(w)|\le C\,\bigl|\exp(\Li(-e^w)/t)\bigr|$.
\end{itemize}
\end{lemma}

\begin{proof}
We use two integrals: for $|\im w|<\pi$,
\begin{equation}\label{eq:twoint}
\int_{\R+i0}\frac{e^{-iw\sigma}}{4\sigma^2\sinh\pi\sigma}\,d\sigma=-\frac i2\,\Li(-e^w),\qquad\int_{\R+i0}\frac{e^{-iw\sigma}}{4\sinh\pi\sigma}\,d\sigma=-\frac i2\,\frac{e^w}{1+e^w}.
\end{equation}
(For $\re w<0$ close the contour in the upper half-plane: the residues at $\sigma=in$, $n\ge1$, are $-(-e^w)^n/(4\pi n^2)$ and $(-e^w)^n/(4\pi)$. Both sides are analytic in the strip.) Since $\pi x=it/2$, the first of them shows that $\Lambda(w)+\Li(-e^w)/t$ is \eqref{eq:Lambda} with $1/\sinh(\pi x\sigma)$ replaced by $r_1(\pi x\sigma)$, $r_1(u)=1/\sinh u-1/u$.

(i) The integral $\int_{\R+i0}e^{-iw\sigma}r_1(\pi x\sigma)/(4\sigma\sinh\pi\sigma)\,d\sigma$ converges for $|\im w|\le\pi$ and is continuous there. Move the contour to $\im\sigma=\frac12$: no pole is crossed, since $r_1$ is regular at $0$, the zeros of $\sinh\pi\sigma$ other than $0$ start at $\sigma=i$, and the poles of $r_1(\pi x\sigma)$ are the points $in/x$, $n\ne0$, with $|\im(i/x)|=\re(1/x)\ge\frac32$. On the new line, with $\sigma=s+\frac i2$: $|e^{-iw\sigma}|=e^{\re w/2+s\,\im w}\le e^{\re w/2}e^{\pi|s|}$ and $|\sinh\pi\sigma|=\cosh\pi s$, so $e^{\pi|s|}/\cosh\pi s\le2$; and $|r_1(u)|\le C\min(|u|,1/|u|)$ for $u=\pi x\sigma$ on the line, because $u$ stays at distance at least $\pi/3$ from the poles $i\pi n$ of $r_1$ (the distance from $i\pi n$ to the line is $\pi\,|n\cos\varphi-|x|/2|$ with $\varphi=\arg x$, and $|x|\le\frac23\cos\varphi$, $\cos\varphi\ge\frac12$) and $|\re u|\ge|u|/3$ for large $|u|$. Hence the integrand is at most $e^{\re w/2}\,C\min(|x|,1/(|x|\,|\sigma|^2))$, and the integral of the minimum over the line is bounded by a constant.

(ii) Let $r_2(u)=r_1(u)+u/6$. On the rays $\arg u=\arg x$ and $\arg x+\pi$ we have $|r_2(u)|\le C|u|^3$: for $|u|\le1$ by the Laurent series, for $|u|\ge1$ because $1/\sinh u$ is bounded there. By \eqref{eq:twoint}, $\Lambda(w)+\Li(-e^w)/t=-\frac t{24}\,e^w/(1+e^w)+\int_\R e^{-iw\sigma}r_2(\pi x\sigma)/(4\sigma\sinh\pi\sigma)\,d\sigma$. The last integral is regular at $0$ and at most $C|x|^3\int_\R|\sigma|^2e^{(\pi-\varepsilon_1)|\sigma|}/(4|\sinh\pi\sigma|)\,d\sigma$, since $|e^{-iw\sigma}|=e^{\sigma\im w}$ on the real line; and $|e^w/(1+e^w)|$ is bounded for $|\im w|\le\pi-\varepsilon_1$.

(iii) For $\re w\le0$ this is (i). For $\re w\ge0$, \eqref{eq:inv} gives $-\Lambda(w)=\Lambda(-w)+t/24-\pi^2/(6t)-w^2/(2t)$, and (i) at $-w$ gives $\Lambda(-w)=-\Li(-e^{-w})/t+O(1)$; by \eqref{eq:Lright}, $-\Li(-e^{-w})-\pi^2/6-w^2/2=\Li(-e^w)$ in the strip.
\end{proof}

By (ii), $1/\Phi_b(w)=\exp(\Li(-e^w)/t)\,(1+O(|t|))$ for $|\im w|\le\pi-\varepsilon_1$.

\begin{lemma}\label{lem:outside}
\begin{itemize}
\item[(i)] Let $x$ be real and in the range, $\re w\le0$ and $\im w\ge-\pi$, and let $N\ge0$ be the least integer with $\im w-2\pi N\le\pi$. Then $1/|\Phi_b(w)|\le C\,2^N\,|\exp(\Li(-e^w)/t)|$.
\item[(ii)] Let $x$ be real and in the range, $\re w\ge x\log2$ and $\im w\le\pi$, and let $M\ge0$ be the least integer with $\im w+2\pi M\ge-\pi$. Then $1/|\Phi_b(w)|\le C\,2^M\,|\exp(\mathcal L(w)/t)|$.
\item[(iii)] Let $x$ be in the range and $w=i\pi-\rho\,e^{-i\delta_1}$ with $\rho\ge0$ and $0\le\delta_1\le\pi/2-\arg x$. Then $1/|\Phi_b(w)|\le C\,2^N\,|\exp(\Li(-e^w)/t)|$ with $N\le1+\rho/(2\pi)$. The same holds for $w=r+2\pi i$ with $r\le-\pi\tan(\arg x)$, with $N=1$.
\end{itemize}
\end{lemma}

\begin{proof}
By Lemma \ref{lem:Fad} (ii), for $N\ge0$,
\[
\frac1{\Phi_b(w)}=\frac{\prod_{j<N}\bigl(1+p^{2j+1}e^{w/x}\bigr)}{\Phi_b(w-2\pi iN)},\qquad
\frac1{\Phi_b(w)}=\frac1{\Phi_b(w+2\pi iN)\,\prod_{j<N}\bigl(1+p^{-(2j+1)}e^{w/x}\bigr)} .
\]
(i) For real $x$, $|p|=1$ and $|e^{w/x}|=e^{\re w/x}\le1$, so each factor of the first product is at most $2$; the point $w-2\pi iN$ lies in the closed strip, has the same real part and the same $e^w$, and Lemma \ref{lem:strip} (iii) applies to it.

(ii) Use the second formula with $N=M$. Now $|e^{w/x}|=e^{\re w/x}\ge2$, so each factor has modulus at least $e^{\re w/x}-1\ge\frac12e^{\re w/x}$, and $\re w/x=2\pi\re w/|t|$. By Lemma \ref{lem:strip} (iii) at the point $w+2\pi iM$ of the strip, where $\Li(-e^w)=\mathcal L$,
\[
\frac1{|\Phi_b(w)|}\le C\,2^M\,e^{-2\pi M\re w/|t|}\,\bigl|\exp\bigl(\mathcal L(w+2\pi iM)/t\bigr)\bigr| .
\]
Since $\mathcal L(w+2\pi iM)-\mathcal L(w)=-2\pi iMw+2\pi^2M^2$ and $1/t=i/|t|$, we have $\re((\mathcal L(w+2\pi iM)-\mathcal L(w))/t)=2\pi M\re w/|t|$, and the two exponentials cancel.

(iii) In the first formula $|p^{2j+1}e^{w/x}|=|\exp((w-i\pi(2j+1))/x)|\le|\exp((w-i\pi)/x)|$ for $j\ge0$, because $|p|\le1$. On the ray, $(w-i\pi)/x=-(\rho/|x|)\,e^{-i(\delta_1+\arg x)}$ has real part $-(\rho/|x|)\cos(\delta_1+\arg x)\le0$. On the line $w=r+2\pi i$, $\re((w-i\pi)/x)=(r\cos\varphi+\pi\sin\varphi)/|x|$ with $\varphi=\arg x$, which is at most $0$ for $r\le-\pi\tan\varphi$. So each factor is at most $2$, and Lemma \ref{lem:strip} (iii) applies to the shifted point, which has $\re w\le0$ and the same $e^w$.
\end{proof}

\begin{lemma}\label{lem:realconv}
Let $x$ be real and in the range, and $a'\in\R$. For every $0<\delta<\pi/2$ the integral $I(a'/b)$ over $L=e^{-i\delta}\R$ converges absolutely, and it does not depend on $\delta$. The same holds for $J(a'/b)$.
\end{lemma}

\begin{proof}
On $L$ we have $w=\rho\,e^{-i\delta}$, $\rho\in\R$, and for real $x$, $|e^{Q(w)/t}|=e^{-\im Q(w)/|t|}$ with $\im Q(w)=-\re w\,(\im w+2\pi a')$. On the left ray, $\re w=-|\rho|\cos\delta$ and $\im w=|\rho|\sin\delta$, so $\im Q=|\rho|\cos\delta\,(|\rho|\sin\delta+2\pi a')$, and by Lemma \ref{lem:outside} (i) the integrand of \eqref{eq:Iw} is at most $C\,2^{1+|\rho|/(2\pi)}e^{\pi^2/(6|t|)}e^{-\im Q/|t|}$, which decays like a Gaussian. On the right ray, for $\rho\cos\delta\ge x\log2$, Lemma \ref{lem:outside} (ii) gives the bound $C\,2^{1+\rho/(2\pi)}\,|\exp((Q+\mathcal L)(w)/t)|$, and $\im(Q+\mathcal L)(w)=-\re w\,(2\im w+2\pi a')+O(1)=\rho\cos\delta\,(2\rho\sin\delta-2\pi a')+O(1)$. The same estimates hold on every ray between two admissible directions, and the zeros of $\Phi_b$ lie on the negative imaginary axis, so the contour may be turned. For $J$ the additional factor $1/(1+e^{w/x})$ is bounded on the rays and has no pole in the regions swept.
\end{proof}

\section{The potential and Laplace's method}\label{sec:laplace}

\subsection{Critical points and heights}
Let $0<a<1$ and let $V_k$ be the potential \eqref{eq:V}, with $\Li(-e^w)$ as in Section \ref{sec:faddeev}; so $V_k=Q+\Li(-e^w)$ with $a'=a+k$ in \eqref{eq:Iw}. In the strip,
\[
V_k'(w)=-w-2\pi i\,(a+k)-\log(1+e^w),\qquad V_k''(w)=-\frac{1+2e^w}{1+e^w},
\]
with the principal logarithm.

\begin{lemma}\label{lem:crit}
Let $W$, $W_1$, $w_0$, $w_1$ be as in Section \ref{sec:setting}.
\begin{itemize}
\item[(i)] $\arg W+\arg(1+W)=2\pi(1-a)$ and $\arg W_1+\arg(1+W_1)=-2\pi a$, with arguments in $(0,\pi)$ and in $(-\pi,0)$ respectively, and $|W(1+W)|=|W_1(1+W_1)|=1$. Hence $V_{-1}'(w_0)=0$ and $V_0'(w_1)=0$.
\item[(ii)] $\im V_{-1}(w_0)=D_{BW}(-W)=-\Vol(z)$ and $\im V_0(w_1)=D_{BW}(-W_1)=+\Vol(z)$.
\item[(iii)] $V_{-1}''(w_0)=-(1+2W)/(1+W)\ne0$ and $V_0''(w_1)=-(1+2W_1)/(1+W_1)\ne0$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) $W(1+W)=e^{-2\pi ia}$ has modulus $1$. Both $W$ and $1+W$ lie in the upper half-plane, so the sum of their arguments lies in $(0,2\pi)$ and is congruent to $-2\pi a$ modulo $2\pi$: it is $2\pi(1-a)$. Hence $w_0+2\pi i(a-1)+\operatorname{Log}(1+W)=0$. For $W_1$ both arguments lie in $(-\pi,0)$, and the sum is $-2\pi a$.

(ii) For real $a$, $\im V_k(w)=\im\Li(-e^w)-\re w\,(\im w+2\pi(a+k))$. At a critical point of (i), $\im w+2\pi(a+k)=-\arg(1+e^w)$, so $\im V_k=\im\Li(-e^w)+\log|e^w|\arg(1+e^w)=D_{BW}(-e^w)$. The function $D_{BW}$ is negative in the lower half-plane and positive in the upper one, and $-W_1=1-(-W)$, so $D_{BW}(-W_1)=-D_{BW}(-W)$.

(iii) $1+2W=0$ would give $W=-\frac12$, which is real.
\end{proof}

For $t$ with $\arg t=\varepsilon-\pi/2$, $0\le\varepsilon<\pi/2$, put $\tau=\tan\varepsilon$ and
\begin{equation}\label{eq:height}
H_\tau(w)=-\im V(w)+\tau\,\re V(w),\qquad\text{so that}\qquad\bigl|e^{V(w)/t}\bigr|=\exp\bigl(\cos\varepsilon\;H_\tau(w)/|t|\bigr),
\end{equation}
because $1/t=ie^{-i\varepsilon}/|t|$. Here $\varepsilon=\arg x$, and $\tau=0$ for real $x$.

\subsection{Laplace's method}
Laplace's method for contour integrals is classical \cite[Chapter 4, \S\S6--7]{O}. We need it with constants that are uniform in $\arg t$ and in the function, and with an integrand that is close to $e^{V/t}$ only near the critical point, so we state and prove the version that is used.

\begin{lemma}\label{lem:laplace}
Let $0\le\varepsilon_1<\pi/2$. Let $\Gamma$ be a contour that consists of finitely many segments, rays and lines, $n$ pieces in all, and let $w^*$ be a point in the interior of one of them, at distance at least $r_1>0$ from its ends, such that no other piece of $\Gamma$ meets the disc $|w-w^*|\le r_1$; let $d$ be the direction of that piece, $|d|=1$. Let $V$ be a continuous function on $\Gamma$ that is analytic in the disc $|w-w^*|<2r_1$, with $V'(w^*)=0$ and $|V''|,|V'''|,|V''''|\le M$ in the disc $|w-w^*|\le r_1$. Let $T$ be a set of numbers $t\ne0$ with $\arg t=\varepsilon-\pi/2$, $0\le\varepsilon\le\varepsilon_1$, and suppose that there are constants $c,C>0$ such that for every $t\in T$, with $\tau=\tan\varepsilon$:
\begin{itemize}
\item[(L1)] $H_\tau(w)-H_\tau(w^*)\le-c\,\min\bigl(|w-w^*|^2,|w-w^*|\bigr)$ for $w\in\Gamma$;
\item[(L2)] $E_t$ is a continuous function on $\Gamma$ with $|E_t(w)|\le C\,e^{C|w-w^*|}\,|e^{V(w)/t}|$ on $\Gamma$ and $|E_t(w)\,e^{-V(w)/t}-1|\le C|t|$ for $w\in\Gamma$, $|w-w^*|\le r_1$.
\end{itemize}
Then there are $t_1>0$ and $C'$, depending only on $n$, $r_1$, $M$, $c$, $C$, $\varepsilon_1$, such that for $t\in T$ with $|t|\le t_1$
\[
\int_\Gamma E_t(w)\,dw=\Bigl(\frac{2\pi t}{-V''(w^*)}\Bigr)^{1/2}e^{V(w^*)/t}\,(1+\rho),\qquad|\rho|\le C'|t|,
\]
with the square root whose quotient by $d$ has positive real part.
\end{lemma}

\begin{proof}
Write $A=|t|$ and $\varsigma=\cos\varepsilon\ge\cos\varepsilon_1$, and divide $E_t$ by $e^{V(w^*)/t}$; so we may assume $V(w^*)=0$. By \eqref{eq:height} and (L1), $|e^{V(w)/t}|\le\exp(-\varsigma c\min(|w-w^*|^2,|w-w^*|)/A)$ on $\Gamma$. Let $A\le\min(\frac14,r_1^3,\varsigma c/(2C))$.

\emph{The tail.} Let $w\in\Gamma$ with $|w-w^*|\ge A^{1/3}$. If $|w-w^*|\le1$, then by (L2) $|E_t(w)|\le Ce^{C}e^{-\varsigma cA^{-1/3}}$. If $|w-w^*|\ge1$, then $|E_t(w)|\le C\exp((C-\varsigma c/A)|w-w^*|)\le C\exp(-\varsigma c\,|w-w^*|/(2A))$. A straight piece meets the disc $|w-w^*|\le1$ in a set of length at most $2$, and on each piece $|w-w^*|$ is at least the distance along the piece from the point of the piece nearest to $w^*$; so the integral of $|E_t|$ over the part of $\Gamma$ with $|w-w^*|\ge A^{1/3}$ is at most $2nCe^Ce^{-\varsigma cA^{-1/3}}+2nC\int_0^\infty e^{-\varsigma c\max(1,s)/(2A)}\,ds\le C''e^{-\varsigma cA^{-1/3}}$.

\emph{The centre.} For $w=w^*+sd$ with $|s|\le A^{1/3}$ we have $V(w)=\frac12V''(w^*)d^2s^2+\frac16V'''(w^*)d^3s^3+R(s)$ with $|R(s)|\le Ms^4/24$. Put $\kappa=-V''(w^*)d^2/(2t)$. Dividing (L1) by $s^2$ and letting $s\to0$ gives $\re\kappa\ge\varsigma c/A$; also $|\kappa|\le M/(2A)$. Let $g(s)=(\frac16V'''(w^*)d^3s^3+R(s))/t$; then $|g(s)|\le M$, $|R(s)/t|\le Ms^4/A$ and $|e^{g}-1-g|\le e^M|g|^2\le e^MM^2s^6/A^2$. By (L2),
\[
E_t(w)=e^{-\kappa s^2}\,e^{g(s)}\,(1+\rho_t(w)),\qquad|\rho_t|\le CA,
\]
and therefore
\begin{align*}
\int_{|s|\le A^{1/3}}E_t(w^*+sd)\,d\,ds&=d\int_{|s|\le A^{1/3}}e^{-\kappa s^2}\Bigl(1+\frac{V'''(w^*)d^3s^3}{6t}\Bigr)ds\\
&\quad+O\Bigl(\int_\R e^{-\varsigma cs^2/A}\Bigl(\frac{s^4}A+\frac{s^6}{A^2}+A\Bigr)ds\Bigr).
\end{align*}
The term with $s^3$ integrates to $0$. The error is $O(A^{3/2})$. The first term is $d\,(\pi/\kappa)^{1/2}$, with the root of positive real part, up to $2\int_{A^{1/3}}^\infty e^{-\varsigma cs^2/A}ds\le(A^{2/3}/(\varsigma c))\,e^{-\varsigma cA^{-1/3}}$. Since $|(\pi/\kappa)^{1/2}|\ge(2\pi A/M)^{1/2}$, all errors, the exponentially small ones included, are $O(A)$ times the main term when $A$ is small, and $d\,(\pi/\kappa)^{1/2}$ is the square root of $2\pi t/(-V''(w^*))$ whose quotient by $d$ has positive real part.
\end{proof}

\section{The decaying state integral}\label{sec:dec}

In this section $0<a<1$, $a'=a$ in \eqref{eq:Iw}, $V=V_0$, and $w_1=r_1+i\eta_1$ with $\eta_1=\arg W_1\in(-\pi,0)$.

\begin{lemma}\label{lem:decline}
On the line $w=r+i\eta_1$, $r\in\R$:
\begin{itemize}
\item[(i)] $\im V(w)-\im V(w_1)\ge c\,\min\bigl((r-r_1)^2,|r-r_1|\bigr)$ with a constant $c>0$;
\item[(ii)] $\re V(w)<\re V(w_1)$ for $r\ne r_1$;
\item[(iii)] $-2\pi a<\eta_1<-\pi a$.
\end{itemize}
The constant $c$ can be chosen locally uniformly in $a$.
\end{lemma}

\begin{proof}
(i) $\frac d{dr}\im V(r+i\eta_1)=\im V'=-\eta_1-2\pi a-\arg(1+e^{r+i\eta_1})=\arg(1+W_1)-\arg(1+e^{r-r_1}W_1)$ by Lemma \ref{lem:crit} (i). For $\im W_1<0$ the argument of $1+\lambda W_1$ decreases strictly from $0$ to $\arg W_1$ as $\lambda$ runs from $0$ to $\infty$. So the derivative is negative for $r<r_1$ and positive for $r>r_1$, it has a simple zero at $r_1$, and it tends to $\arg(1+W_1)<0$ and to $\arg(1+W_1)-\arg W_1>0$ at the two ends.

(ii) Let $R(r)=\re V(r+i\eta_1)$. Then $R'(r)=\re V'=-r-\log|1+e^{r+i\eta_1}|=-\frac12\log g(e^r)$ with
\[
g(\lambda)=\lambda^2\,|1+\lambda e^{i\eta_1}|^2=\lambda^4+2\gamma\lambda^3+\lambda^2,\qquad\gamma=\cos\eta_1 ,
\]
and $g(|W_1|)=|W_1(1+W_1)|^2=1$. We show that $g<1$ on $(0,|W_1|)$ and $g>1$ on $(|W_1|,\infty)$; then $R$ increases up to $r_1$ and decreases after it. We have $g(0)=0$, $g(\infty)=\infty$ and $g'(\lambda)=2\lambda(2\lambda^2+3\gamma\lambda+1)$. If $\gamma\ge-2\sqrt2/3$, the quadratic factor has no change of sign on $\lambda>0$, so $g$ increases strictly and takes the value $1$ once. If $-1<\gamma<-2\sqrt2/3$, then $g$ increases on $(0,\lambda_-)$, decreases on $(\lambda_-,\lambda_+)$ and increases on $(\lambda_+,\infty)$, where $\lambda_\pm=(3|\gamma|\pm(9\gamma^2-8)^{1/2})/4$ and $\frac12<\lambda_-<2^{-1/2}$. At the local maximum, $g(\lambda_-)=\lambda_-^2(1-2|\gamma|\lambda_-+\lambda_-^2)\le\frac12(1-\frac{4\sqrt2}3\cdot\frac12+\frac14)<0.16$, because $1-\frac{4\sqrt2}3\lambda+\lambda^2$ decreases on $[\frac12,2^{-1/2}]$. So $g<1$ on $(0,\lambda_+]$, and on $[\lambda_+,\infty)$ it increases strictly to $\infty$: again the value $1$ is taken once.

(iii) By Lemma \ref{lem:crit} (i), $\eta_1+2\pi a=-\arg(1+W_1)>0$, and $2\eta_1+2\pi a=\arg W_1-\arg(1+W_1)<0$, because adding $1$ to a point of the lower half-plane increases its argument.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:integrals} (i)]
\emph{The contour.} We move the contour of \eqref{eq:Iw} from the image of $L$ to the line $\Gamma=\{r+i\eta_1\}$. The zeros of $\Phi_b$ are the points $w=-i\pi(1+x)-2\pi ixk-2\pi in$, $k,n\ge0$, with $\im w\le-\pi(1+\re x)<-\pi$; they lie below $L$ (Section \ref{sec:kernel}) and below $\Gamma$, so the integrand is analytic between $L$ and $\Gamma$. For $x\in\HH$ the two right ends, and the two left ends, lie in one sector of Gaussian decay of Section \ref{sec:kernel} (in the variable $y$ the directions are $-\delta$ and $-\arg b$ on the right, $\pi-\delta$ and $\pi-\arg b$ on the left). For real $x$ we close by the segments $\re w=\mp R$. On the left one, $\eta_1\le\im w\le R\tan\delta$, and by Lemma \ref{lem:outside} (i) the integrand is at most $C\,2^N\exp(-\im V(w)/|t|)$ with $V=Q+\Li(-e^w)$ and
\[
\im V(-R+i\eta)\ge R\,(\eta+2\pi a)-\frac{\pi^2}6\ge R\,(\eta_1+2\pi a)+R\,(\eta-\eta_1)-\frac{\pi^2}6 ,
\]
where $\eta_1+2\pi a>0$ by Lemma \ref{lem:decline} (iii); since $2^N\le4\cdot2^{(\eta-\eta_1)/(2\pi)}$, the integrand is at most $C'e^{-R(\eta_1+2\pi a)/|t|}$ for $R\ge|t|$, and the integral over the segment tends to $0$. On the right one, $-R\tan\delta\le\im w\le\eta_1$, and by Lemma \ref{lem:outside} (ii) the integrand is at most $C\,2^M\exp(-\im(Q+\mathcal L)(w)/|t|)$ with $\im(Q+\mathcal L)(R+i\eta)\ge-R\,(2\eta+2\pi a)-C=R\,(-2\eta_1-2\pi a)+2R\,(\eta_1-\eta)-C$, where $-2\eta_1-2\pi a>0$; it tends to $0$ in the same way. Hence $I(a/b)=\frac1{2\pi b}\int_\Gamma e^{Q(w)/t}/\Phi_b(w)\,dw$ for every $x$ in the range.

\emph{Laplace's method.} We apply Lemma \ref{lem:laplace} to $\Gamma$, $w^*=w_1$, $d=1$, $E_t=e^{Q/t}/\Phi_b$ and all $t$ with $x$ in the range. (L1): by Lemma \ref{lem:decline} (i), (ii), for every $\tau\ge0$,
\begin{align*}
H_\tau(w)-H_\tau(w_1)&=-(\im V(w)-\im V(w_1))+\tau\,(\re V(w)-\re V(w_1))\\
&\le-c\,\min\bigl((r-r_1)^2,|r-r_1|\bigr).
\end{align*}
(L2): $\Gamma$ lies in the strip at distance $\pi-|\eta_1|$ from its edges, so Lemma \ref{lem:strip} (iii) gives $|E_t|\le C|e^{V/t}|$ on $\Gamma$ and Lemma \ref{lem:strip} (ii) gives $E_t=e^{V/t}(1+O(|t|))$ on all of $\Gamma$. With $-V''(w_1)=(1+2W_1)/(1+W_1)$ the lemma gives the formula of the theorem, with the principal square root (its quotient by $d=1$ has positive real part). By Lemma \ref{lem:crit} (ii), $|e^{V_0(w_1)/t}|=e^{-\Vol(z)/|t|}$ for real $x$. All constants are locally uniform in $a$.
\end{proof}

\section{The growing state integral}\label{sec:grow}

In this section $0<a<1$, $a'=a-1$ in \eqref{eq:Iw}, $V=V_{-1}$, $\eta^*=2\pi(1-a)\in(0,2\pi)$, and $w_0=r_0+i\eta_0$ with $0<\eta_0<\pi$. So $\im Q(r+i\eta)=r\,(\eta^*-\eta)$, and $\eta_0+\arg(1+W)=\eta^*$ by Lemma \ref{lem:crit} (i).

\subsection{The contour at real \texorpdfstring{$x$}{x}}
Let $\mathsf C=\mathsf C_1\cup\dots\cup\mathsf C_5$, from left to right:
\begin{itemize}
\item[$\mathsf C_1$:] $w=r+2\pi i$, $r$ from $-\infty$ to $0$;
\item[$\mathsf C_2$:] $w=i\eta$, $\eta$ from $2\pi$ down to $\pi$;
\item[$\mathsf C_3$:] $w=r+i\pi$, $r$ from $0$ to $r_0$;
\item[$\mathsf C_4$:] $w=r_0+i\eta$, $\eta$ from $\pi$ down to $0$;
\item[$\mathsf C_5$:] $w=r$, $r$ from $r_0$ to $+\infty$.
\end{itemize}
On $\mathsf C_1$ and $\mathsf C_2$, where $\re w\le0$, the dilogarithm in $V$ is the periodic power series; on $\mathsf C_3$, $\mathsf C_4$, $\mathsf C_5$ it is the principal value in the closed strip. The two agree at $i\pi$, so $V$ is continuous on $\mathsf C$.

\begin{lemma}\label{lem:heights}
\begin{itemize}
\item[(i)] On $\mathsf C_1$: $\im V=2\pi a\,|r|\ge0$.
\item[(ii)] On $\mathsf C_2$: $\im V=\mathrm{Cl}_2(\eta-\pi)\ge0$, where $\mathrm{Cl}_2(\theta)=\sum_{n\ge1}\sin(n\theta)/n^2$.
\item[(iii)] On $\mathsf C_3$: $\im V=(\eta^*-\pi)\,r$ for $r\le0$ and $\im V=-2\pi a\,r$ for $r\ge0$; it is linear between its value $0$ at $i\pi$ and its value at the corner $r_0+i\pi$.
\item[(iv)] On $\mathsf C_4$: $\im V$ decreases strictly for $\eta$ in $(0,\eta_0]$ and increases strictly on $[\eta_0,\pi)$, with a non-degenerate minimum $-\Vol(z)$ at $w_0$.
\item[(v)] On $\mathsf C_5$: $\im V=\eta^*r$.
\end{itemize}
Hence there is $c>0$, locally uniform in $a$, with $\im V(w)-\im V(w_0)\ge c\,\min(|w-w_0|^2,|w-w_0|)$ on $\mathsf C$.
\end{lemma}

\begin{proof}
(i) $e^w=e^r$ is real, so the dilogarithm is real, and $\im Q=r(\eta^*-2\pi)=-2\pi ar$. (ii) $Q(i\eta)$ is real, and $\im\Li(-e^{i\eta})=\im\Li(e^{i(\eta-\pi)})=\mathrm{Cl}_2(\eta-\pi)$, which is non-negative for $0\le\eta-\pi\le\pi$. (iii) $\im Q=r(\eta^*-\pi)$ and $-e^w=e^r$. For $r\le0$ the dilogarithm is real. For $r\ge0$ the boundary value from inside the strip is $\Li(e^r-i0)$, with imaginary part $-\pi r$, and $\eta^*-2\pi=-2\pi a$. On $\mathsf C_3$ the sign of $r$ does not change. (At $a=\frac12$, where $r_0=0$, the piece $\mathsf C_3$ is a point and $\mathsf C_4$ continues $\mathsf C_2$; the critical point $w_0=2\pi i/3$ is at distance $\pi/3$ from $i\pi$.) (iv) $\frac d{d\eta}\im V(r_0+i\eta)=\re V'=-r_0-\log|1+e^{r_0+i\eta}|=:f(\eta)$. Since $|1+e^{r_0}e^{i\eta}|^2=1+2e^{r_0}\cos\eta+e^{2r_0}$ decreases strictly on $(0,\pi)$, $f$ increases strictly, and $f(\eta_0)=-\log|W(1+W)|=0$ with $f'(\eta_0)>0$. The value at $w_0$ is $-\Vol(z)$ by Lemma \ref{lem:crit} (ii). (v) The dilogarithm is real and $\im Q=\eta^*r$.

By (iv) the values of $\im V$ at the two ends of $\mathsf C_4$ exceed $\im V(w_0)$. So on $\mathsf C_3$, $\im V\ge\min(0,\im V(r_0+i\pi))>\im V(w_0)$; on $\mathsf C_5$, $\im V\ge\eta^*r_0>\im V(w_0)$, and it grows linearly; on $\mathsf C_1$, $\mathsf C_2$, $\im V\ge0>-\Vol(z)$, with linear growth on $\mathsf C_1$. Together with the non-degenerate minimum this gives the last statement.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:integrals} (ii) for real $x$]
\emph{The contour.} Let $x$ be real and in the range. The zeros of $\Phi_b$ lie on the negative imaginary axis below $-i\pi$, outside the two regions between the image of $L$ and $\mathsf C$. In the left region $\re w\le0$ and $\im w\ge0$, and by Lemma \ref{lem:outside} (i) the integrand is at most $C\,2^N\exp(-\im V/|t|)$ with $\im V(-R+i\eta)\ge R\,(\eta-\eta^*)-\pi^2/6$; on the closing segment $\re w=-R$ we have $2\pi\le\eta\le R\tan\delta$ and $\eta-\eta^*\ge2\pi a$. In the right region, for $\re w=R\ge x\log2$, we have $-R\tan\delta\le\im w\le0$, and by Lemma \ref{lem:outside} (ii) the integrand is at most $C\,2^M\exp(-\im(Q+\mathcal L)/|t|)$ with $\im(Q+\mathcal L)(R+i\eta)\ge R\,(\eta^*-2\eta)-C\ge R\,\eta^*+2R|\eta|-C$. As in Section \ref{sec:dec} the integrals over the closing segments tend to $0$, and $I((a-1)/b)=\frac1{2\pi b}\int_{\mathsf C}e^{Q/t}/\Phi_b\,dw$.

\emph{Laplace's method.} We apply Lemma \ref{lem:laplace} to $\Gamma=\mathsf C$, $w^*=w_0$ on $\mathsf C_4$, $d=-i$, and real $x$ ($\tau=0$). (L1) is Lemma \ref{lem:heights}. (L2): on $\mathsf C_3$, $\mathsf C_4$, $\mathsf C_5$, which lie in the closed strip, $|E_t|\le C|e^{V/t}|$ by Lemma \ref{lem:strip} (iii); on $\mathsf C_1$, $\mathsf C_2$ the same holds with $2C$ by Lemma \ref{lem:outside} (i), where $N\le1$; and near $w_0$, which has $0<\eta_0<\pi$, Lemma \ref{lem:strip} (ii) applies. ($\mathsf C_2$ runs through poles of $\Phi_b$; these are zeros of the integrand.) With $-V''(w_0)=(1+2W)/(1+W)$ the lemma gives the formula of the theorem, with the square root whose quotient by $-i$ has positive real part, and $|e^{V_{-1}(w_0)/t}|=e^{\Vol(z)/|t|}$.
\end{proof}

\subsection{A sector}
For $\arg x=\varphi>0$ the bound of Lemma \ref{lem:outside} is not available on the imaginary axis. We tilt the first two pieces. Fix $\varphi_1>0$ with
\begin{equation}\label{eq:phi1}
\tfrac32\,\pi^2\tan\varphi_1<\tfrac12\Vol(z),
\end{equation}
let $\delta_1=\pi/2-\varphi_1$ and $\mathsf P=-\pi\tan\varphi_1+2\pi i$, and let
\begin{itemize}
\item[$\mathsf C_1'$:] $w=r+2\pi i$, $r$ from $-\infty$ to $-\pi\tan\varphi_1$;
\item[$\mathsf C_2'$:] the segment from $\mathsf P$ to $i\pi$, that is $w=i\pi-\rho\,e^{-i\delta_1}$, $0\le\rho\le\pi/\cos\varphi_1$,
\end{itemize}
and $\mathsf C'=\mathsf C_1'\cup\mathsf C_2'\cup\mathsf C_3\cup\mathsf C_4\cup\mathsf C_5$.

\begin{proof}[Proof of Theorem \ref{thm:integrals} (ii) in a sector]
\emph{Heights at $\tau=0$.} On $\mathsf C_1'$ still $\im V=2\pi a|r|\ge0$. On $\mathsf C_2'$ write $w=r+i\eta$ with $|r|=(\eta-\pi)\tan\varphi_1$ and $\theta=\eta-\pi\in[0,\pi]$. Then $\im V=|r|\,(\eta-\eta^*)+\im\Li(e^{-|r|}e^{i\theta})$, and since $\frac\partial{\partial\log\varrho}\im\Li(\varrho e^{i\theta})=-\arg(1-\varrho e^{i\theta})\in[0,(\pi-\theta)/2]$ for $0<\varrho\le1$, we get $\im\Li(e^{-|r|}e^{i\theta})\ge\mathrm{Cl}_2(\theta)-|r|(\pi-\theta)/2$. Hence $\im V\ge-|r|\,(\eta^*-\eta)_+-|r|\,(2\pi-\eta)/2\ge-\frac32\pi^2\tan\varphi_1>-\frac12\Vol(z)$ by \eqref{eq:phi1}. With Lemma \ref{lem:heights} for the other pieces, $\im V(w)-\im V(w_0)\ge c\,\min(|w-w_0|^2,|w-w_0|)$ on $\mathsf C'$.

\emph{$\tau>0$.} $\re V$ is continuous on $\mathsf C'$, it tends to $-\infty$ on $\mathsf C_1'$ and on $\mathsf C_5$, and $V'(w_0)=0$; so $\re V(w)-\re V(w_0)\le M\min(|w-w_0|^2,|w-w_0|)$ on $\mathsf C'$ for some $M$. Hence (L1) holds for $0\le\tau\le c/(2M)$, with $c/2$ in place of $c$.

\emph{Bounds.} Let $0\le\arg x\le\varphi_1$. On $\mathsf C_3$, $\mathsf C_4$, $\mathsf C_5$ Lemma \ref{lem:strip} (iii) applies, and on $\mathsf C_2'$ and $\mathsf C_1'$ Lemma \ref{lem:outside} (iii), with $N\le1$ (on $\mathsf C_2'$, $\rho/(2\pi)\le1/(2\cos\varphi_1)<1$). So (L2) holds as before.

\emph{The contour.} For $x\in\HH$ the ends of $\mathsf C'$ and of the image of $L$ lie in the sectors of Gaussian decay of Section \ref{sec:kernel}, and the zeros of $\Phi_b$ lie below both; so the contour may be moved from $L$ to $\mathsf C'$. For real $x$ the argument is that of the first part.

Lemma \ref{lem:laplace} now gives (ii) for $0\le\arg x\le\varepsilon(a):=\min(\varphi_1,\arctan(c/(2M)))$.
\end{proof}

\begin{remark}\label{rem:sector}
The proof does not give a value for $\varepsilon(a)$, and \eqref{eq:phi1} is crude (the formal proof of Section \ref{sec:comp} takes $\varepsilon(a)=\arctan(\Vol(z)/1800)$); in tests kept in the repository the formula of (ii) holds numerically up to $\arg x=\pi/3$ at $a=0.3$, $0.5$, $0.8$, so the small sector is a feature of the proof. For the decaying integral the horizontal line through the critical point is a path of descent in the whole range; for the growing one $\im V$ has a maximum at $w_0$ along the horizontal line through $w_0$, since $\frac d{dr}\im V(r+i\eta_0)=\arg(1+W)-\arg(1+e^{r-r_0}W)$ is positive for $r<r_0$ and negative for $r>r_0$, and at real $x$ the integral over that line does not converge. This is why the contour turns at $w_0$.
\end{remark}

\section{The kernel integral at real \texorpdfstring{$x$}{x}}\label{sec:J}

\begin{proposition}\label{prop:J}
Let $x$ be real and in the range, so $0<x\le\frac23$, and $0<a<1$. Then
\[
J(a/b)=\int_\R\frac{e^{-\pi iy^2+2\pi ay/b}}{\Phi_b(y)\,(1+e^{2\pi y/b})}\,dy,\qquad|J(a/b)|\le\frac b{2\sin\pi a},\qquad|P\,J(a/b)|\le\frac1{2\sqrt2\,\sin\pi a}.
\]
\end{proposition}

\begin{proof}
\emph{On the real line.} $|e^{-\pi iy^2}|=1$ and $|\Phi_b(y)|=1$ by Lemma \ref{lem:Fad} (iii), so with $s=y/b$ the integrand has modulus $e^{2\pi as}/(1+e^{2\pi s})$, and $\int_\R e^{2\pi as}/(1+e^{2\pi s})\,b\,ds=b/(2\sin\pi a)$. For real $x$, $t$ is purely imaginary, so $|P|=2^{-1/2}/b$ by \eqref{eq:P}.

\emph{Turning the contour.} By Lemma \ref{lem:realconv}, $J(a/b)$ does not depend on $\delta$; choose $\delta$ so small that $b^2\tan\delta\le\pi\min(a,1-a)$. Between $L$ and $\R$ lie the two wedges $\pi-\delta\le\arg y\le\pi$ and $-\delta\le\arg y\le0$. The poles of the kernel are on the imaginary axis and the zeros of $\Phi_b$ on the negative imaginary axis, so the integrand is analytic in the wedges. Let $y=R\,e^{i(\pi-\theta)}$, $0\le\theta\le\delta$, be a point of the left wedge, so $w=2\pi by$ has $\re w=-2\pi bR\cos\theta$ and $\im w=2\pi bR\sin\theta$. By Lemma \ref{lem:outside} (i), $1/|\Phi_b|\le C\,2^{1+bR\sin\theta}e^{\pi^2/(6|t|)}$; $|e^{-\pi iy^2}|\le1$; and $|e^{2\pi as}/(1+e^{2\pi s})|\le2\,e^{-2\pi a(R/b)\cos\theta}$ as soon as $(R/b)\cos\delta\ge1$. By the choice of $\delta$, $2^{bR\sin\theta}\le e^{\pi a(R/b)\cos\theta}$, so the integrand is at most $C'e^{-\pi a(R/b)\cos\delta}$ on the arc, whose length is $R\delta$. In the right wedge, for $y=R\,e^{-i\theta}$ and $\re w\ge x\log2$, Lemma \ref{lem:outside} (ii) gives $|e^{Q/t}/\Phi_b|\le C\,2^{1+bR\sin\theta}\exp(-\im(Q+\mathcal L)(w)/|t|)$ with $\im(Q+\mathcal L)\ge-2\pi a\re w-C$, and $|1/(1+e^{w/x})|\le2e^{-\re w/x}=2e^{-2\pi\re w/|t|}$; together the integrand is at most $C'\,2^{bR\sin\theta}e^{-2\pi(1-a)(R/b)\cos\theta}\le C'e^{-\pi(1-a)(R/b)\cos\delta}$. So the arcs contribute nothing as $R\to\infty$.
\end{proof}

The bound holds for every real $x$ in the range, not only asymptotically, although the constants that justify the turn of the contour depend on $x$.

\section{Even roots of unity and the volume rule}\label{sec:even}

Throughout this section $X=2M$ is an even integer, $X\ge2$, $q_0=e^{2\pi i/X}$, so that $q_0^M=-1$, and $0<a<1$, $z=e^{2\pi ia}$.

\subsection{The path}
Let $x=1/X+i\epsilon$ with $\epsilon>0$. Then $q=q_0\,e^{-2\pi\epsilon}$ lies on the radius through $q_0$. Since $-\pi i/x=-\pi iX/(1+\epsilon^2X^2)-\pi\epsilon X^2/(1+\epsilon^2X^2)$ and $X$ is even,
\[
|p|=\exp\Bigl(-\frac{\pi\epsilon X^2}{1+\epsilon^2X^2}\Bigr),\qquad\frac p{|p|}=\exp\Bigl(\frac{\pi i\,\epsilon^2X^3}{1+\epsilon^2X^2}\Bigr).
\]
So $p\to1$ as $\epsilon\to0$, with $1-|p|=\pi\epsilon X^2\,(1+o(1))$ and $|1-p/|p||\le\pi\epsilon^2X^3$, hence
\begin{equation}\label{eq:stolz}
|1-p|\le(1-|p|)+\bigl|1-p/|p|\bigr|\le\tfrac32\,(1-|p|)\qquad\text{for small }\epsilon .
\end{equation}
Further $|T|=|p|^{1-2a}$, and $p\,T=e^{2\pi i(a-1)/x}\to e^{2\pi i(a-1)X}=z^X$. For small $\epsilon$ the point $x$ is in the range, because $\arg x\to0$ and $\re(1/x)\to X\ge2$.

\subsection{Three lemmas}

\begin{lemma}\label{lem:radial}
Let $|z|\le1$. As $\rho\to1^-$,
\[
F(z;\rho\,q_0)\ \longrightarrow\ \sum_{n<M}z^n\,q_0^{n(n+1)/2}\,(-q_0;q_0)_n .
\]
\end{lemma}

\begin{proof}
Let $q=\rho q_0$ and $\delta=1-\rho$, with $X\delta\le1$. The terms with $n<M$ are continuous in $q$, so it suffices to show that $\sum_{n\ge M}\rho^{n(n+1)/2}\,|(-q;q)_n|\to0$.

\emph{Blocks.} For $m\ge0$ let $B_m=\prod_{j=1}^X(1+q^{mX+j})=\prod_{j=1}^X(1+c_j\,q_0^j)$ with $c_j=\rho^{mX+j}$, and let $c=\rho^{(m+1)X}$, so $0\le c_j-c\le X\delta$. Since $X$ is even, $\prod_{j=1}^X(1+c\,q_0^j)=1-c^X$. Writing $1+c_jq_0^j=(1+c\,q_0^j)+(c_j-c)\,q_0^j$ and expanding the product,
\[
\bigl|B_m-(1-c^X)\bigr|\le(2+X\delta)^X-2^X\le X^2\,3^{X-1}\,\delta,
\]
and $0\le1-c^X=1-\rho^{(m+1)X^2}\le\min(1,(m+1)X^2\delta)$. So with $C=X^2(1+3^{X-1})$,
\[
|B_m|\le\min\bigl(1+C\delta,\ (m+1)\,C\delta\bigr).
\]

\emph{The terms with $M\le n<X$.} $(-q;q)_n$ contains the factor $1+q^M=1-\rho^M\le M\delta$, and its other factors are at most $2$. These finitely many terms tend to $0$.

\emph{The terms with $n\ge X$.} Write $n=BX+r$ with $B\ge1$ and $0\le r<X$. Then $|(-q;q)_n|\le2^X\prod_{m<B}|B_m|$. Let $B_1=\lfloor1/(2C\delta)\rfloor$. For $B\le B_1$ every factor $(m+1)C\delta$ with $m<B$ is at most $\frac12$, so the product is at most $\min(C\delta,2^{-B})$, and $\sum_{B\ge1}\min(C\delta,2^{-B})\to0$ as $\delta\to0$. For $B>B_1$ the product is at most $2^{-B_1}(1+C\delta)^{B}\le2^{-B_1}e^{C\delta B}$, and $\rho^{n(n+1)/2}\le e^{-\delta n^2/2}\le e^{-\delta B^2X^2/2}$. The sum over $B$ of $e^{C\delta B-\delta B^2X^2/2}$ is $O(\delta^{-1/2})$, so this part is $O(\delta^{-1/2}\,2^{-1/(2C\delta)})$. Each $B$ stands for $X$ values of $n$, and $|z|^n\le1$.
\end{proof}

\begin{lemma}\label{lem:dual}
As $p\to1$ with $|p|<1$ and $|1-p|\le\frac32(1-|p|)$,
\[
\sup_{|T|\le1/|p|}\bigl|\cW(T;p)-1\bigr|\ \longrightarrow\ 0 .
\]
\end{lemma}

\begin{proof}
For $|T|\le1/|p|$ the $k$-th term of $\cW(T;p)$ is at most $|p|^{k^2}\,|(p;p^2)_k|$. Let $\delta=1-|p|\le\frac1{100}$ and $j_1=\lfloor1/(3\delta)\rfloor$. We use $|1-p^k|\le k\,|1-p|\le\frac32k\delta$ and $|1-p^k|\le1+|p|^k$.

For $1\le k\le j_1$ each factor of $(p;p^2)_k$ is at most $(2i+1)\cdot\frac32\delta\le(2i+1)/(2j_1)\le1$, so $|(p;p^2)_k|\le\frac32\delta$, and also
\[
|(p;p^2)_k|\le\frac{(2k-1)!!}{(2k)^k}=\frac{(2k)!}{k!\,(4k)^k}\le\frac e{\sqrt\pi}\,e^{-k}\le2e^{-k},
\]
by the bounds $\sqrt{2\pi}\,n^{n+1/2}e^{-n}\le n!\le e\,n^{n+1/2}e^{-n}$. The sum of $\min(\frac32\delta,2e^{-k})$ over $k\ge1$ tends to $0$ with $\delta$.

For $k>j_1$,
\[
|(p;p^2)_k|\le|(p;p^2)_{j_1}|\prod_{i\ge j_1}\bigl(1+|p|^{2i+1}\bigr)\le2e^{-j_1}\exp\Bigl(\frac{|p|^{2j_1+1}}{1-|p|^2}\Bigr)\le2e\,\exp\Bigl(-\frac1\delta\Bigl[\frac13-\frac{e^{-2/3+\delta}}{2-\delta}\Bigr]\Bigr),
\]
because $j_1>1/(3\delta)-1$, $|p|^{2j_1+1}\le e^{-\delta(2j_1+1)}\le e^{-2/3+\delta}$ and $1-|p|^2=\delta(2-\delta)$. For $\delta\le\frac1{100}$ the bracket is at least $\frac13-0.2607>0.07$. Since $\sum_{k\ge0}|p|^{k^2}\le1+\int_0^\infty e^{-\delta s^2}ds=O(\delta^{-1/2})$, the sum over $k>j_1$ is $O(\delta^{-1/2}e^{-0.07/\delta})$.
\end{proof}

\begin{lemma}\label{lem:cont}
Let $x_0$ be real and in the range, $a'\in\R$, $0\le a\le1$ and $L=e^{-i\delta}\R$ with $0<\delta\le\pi/6$. As $x\to x_0$ inside the range,
\[
I(a'/b)\to I(a'/b)\big|_{x=x_0},\qquad J(a/b)\to J(a/b)\big|_{x=x_0},
\]
where for $x\in\HH$ the integrals are those of \eqref{eq:IJ} with the products \eqref{eq:Phi} and for $x=x_0$ those with Faddeev's function at real $b$.
\end{lemma}

\begin{proof}
By Lemma \ref{lem:Fad}, for $x\in\HH$ the products are Faddeev's function, which is analytic in $b$ on $\re b>0$ and continuous in $(b,y)$ away from its zeros and poles: the integral \eqref{eq:Fint} is continuous in $(b,y)$ for $|\im y|<\re(b+1/b)/2$, and the functional equations carry this to the other strips. The zeros of $\Phi_b$ are among the points $-c_b-ibk-in/b$; for $\beta=\arg b\ge0$ their arguments lie within $\beta$ of $-\pi/2$ and their moduli are at least $\frac12$, so for small $\beta$ they stay away from $L$. Hence the integrands converge pointwise on $L$, and it suffices to bound them by an integrable function that does not depend on $x$, for $x$ in the range with $|x-x_0|\le x_0/2$ and $\varphi=\arg x\le\delta$.

Let $y=r\,e^{-i\delta}$, $r\in\R$. Then $|e^{-\pi iy^2}|=e^{-\pi r^2\sin2\delta}$, which does not depend on $x$, and $|e^{2\pi(a'/b)y}|\le e^{2\pi|a'|\,|r|/|b|}$. In the variable $w=2\pi by$ the line is $w=\pm\rho\,e^{-i\delta'}$ with $\rho=2\pi|b|\,|r|$ and $\delta'=\delta-\beta$; here $\delta'\ge\delta/2>0$ and $\delta'+\varphi=\delta+\beta\le\pi/4$.

\emph{Near the origin}, $\rho\le\pi$: the point $w$ lies in the closed strip, and by Lemma \ref{lem:strip} (iii) $1/|\Phi_b(w)|\le C\,|\exp(\Li(-e^w)/t)|\le C'$, because $\Li(-e^w)$ is bounded for $|w|\le\pi$ and $|t|\ge\pi x_0$.

\emph{Left ray}, $w=-\rho\,e^{-i\delta'}$, $\rho\ge\pi$. Here $\re w\le0$ and $\im w\ge0$. Let $N$ be the least integer with $\im w-2\pi N\le\pi$, so $N\le1+\rho/(2\pi)$. As in the proof of Lemma \ref{lem:outside} (iii), in the first formula there $|p^{2j+1}e^{w/x}|\le|\exp((w-i\pi)/x)|$, and
\[
\re\frac{w-i\pi}x=-\frac\rho{|x|}\cos(\delta'+\varphi)-\frac\pi{|x|}\sin\varphi\le0 .
\]
So each factor is at most $2$, and Lemma \ref{lem:strip} (iii) at the shifted point gives $1/|\Phi_b(w)|\le C\,2^{1+\rho/(2\pi)}\,e^{\pi^2/(6|t|)}$.

\emph{Right ray}, $w=\rho\,e^{-i\delta'}$, $\rho\ge\pi$. Here $\re(w/x)=(\rho/|x|)\cos(\delta'+\varphi)\ge\pi/(\sqrt2\,|x|)\ge\log2$. Let $M$ be the least integer with $\im w+2\pi M\ge-\pi$, so $M\le1+\rho/(2\pi)$. In the second formula of the proof of Lemma \ref{lem:outside}, $|p^{-(2j+1)}e^{w/x}|\ge|e^{w/x}|\ge2$, so each factor has modulus at least $\frac12|p|^{-(2j+1)}|e^{w/x}|$ and the product at least $2^{-M}\,|p|^{-M^2}\,|e^{Mw/x}|$. By Lemma \ref{lem:strip} (iii) at the point $w+2\pi iM$ of the strip,
\[
\frac1{|\Phi_b(w)|}\le C\,2^M\,|p|^{M^2}\,\bigl|e^{-Mw/x}\bigr|\,\bigl|\exp\bigl(\mathcal L(w+2\pi iM)/t\bigr)\bigr| .
\]
Now $\mathcal L(w+2\pi iM)-\mathcal L(w)=-2\pi iMw+2\pi^2M^2$, and divided by $t=-2\pi ix$ this is $Mw/x+i\pi M^2/x$, with $e^{i\pi M^2/x}=p^{-M^2}$. The three factors cancel, and
\[
\frac1{|\Phi_b(w)|}\le C\,2^M\,\bigl|\exp(\mathcal L(w)/t)\bigr|\le C\,2^{1+\rho/(2\pi)}\,e^{\pi^2/(3|t|)}\,\bigl|e^{-w^2/(2t)}\bigr|,
\]
and $e^{-w^2/(2t)}=e^{-\pi iy^2}$ has modulus at most $1$ on $L$.

Together, the integrand of $I(a'/b)$ is at most $C''e^{C''|r|-\pi r^2\sin2\delta}$ with a constant that does not depend on $x$, and the first statement follows by dominated convergence. For $J$ the integrand is that of $I(0)$ times $e^{as}/(1+e^s)$ with $s=2\pi y/b$, a point of the line through $0$ with direction $e^{-i(\delta+\beta)}$, $\delta+\beta\le\pi/4$. For $\re s\ge1$ this factor is at most $e/(e-1)$ (as $a\le1$), for $\re s\le-1$ at most $1/(1-e^{-1})$ (as $a\ge0$), and for $|\re s|\le1$ we have $|\im s|\le1$, a compact set without zeros of $1+e^s$.
\end{proof}

\subsection{Proof of Theorem \ref{thm:even}}
Let $x=1/X+i\epsilon$ and $L=e^{-i\pi/6}\R$. For $\epsilon>0$ Theorem \ref{thm:exact} holds, and we let $\epsilon\to0$. On the left, $F(z;q)$ tends to the finite sum by Lemma \ref{lem:radial}. On the right, $P$ and $e^{-\pi ia}$ are continuous; $\cW(T;p)\to1$ and $\cW(p^2T;p)\to1$ by \eqref{eq:stolz} and Lemma \ref{lem:dual}, since $|T|=|p|^{1-2a}\le1/|p|$ and $|p^2T|\le1$; $p\,T\to z^X$; and the three integrals tend to the integrals with Faddeev's function at $b=X^{-1/2}$ by Lemma \ref{lem:cont}. At real $x$ the integrals do not depend on $\delta$ (Lemma \ref{lem:realconv}). \qed

\subsection{The leading term}

\begin{lemma}\label{lem:leading}
Let $x>0$ be real, so $t=-i|t|$, and let $A$ be the square root of $2\pi t(1+W)/(1+2W)$ whose product with $i$ has positive real part. Then $A$ is the principal root, and
\[
-i\,P\,e^{-\pi ia}\;\frac{A\,e^{V_{-1}(w_0)/t}}{2\pi b}=\Pi\,e^{t/6},\qquad|\Pi|=\Bigl(\frac\pi{|t|}\Bigr)^{1/2}\Bigl|\frac{1+W}{1+2W}\Bigr|^{1/2}e^{\Vol(z)/|t|}.
\]
\end{lemma}

\begin{proof}
Let $\theta=\arg(1+W)$, $\eta_0=\arg W$ and $\nu=\arg(1+2W)$, all in $(0,\pi)$; by Lemma \ref{lem:crit} (i), $\theta+\eta_0=2\pi(1-a)$. First, $\re((1+W)/(1+2W))>0$: this quotient is $\frac12+\frac12(1+2W)^{-1}$, and its real part is positive unless $|W+\frac34|\le\frac14$; but then $|W|\le1$ and $|1+W|\le\frac12$, which contradicts $|W(1+W)|=1$. So $|\theta-\nu|<\pi/2$, the number $2\pi t(1+W)/(1+2W)$ has the argument $-\pi/2+\theta-\nu\in(-\pi,0)$, its principal root has the argument $\psi=-\pi/4+(\theta-\nu)/2\in(-\pi/2,0)$, and $i$ times this root has positive real part. So $A$ is the principal root.

Since $2\pi b^2=2\pi x=it=|t|$, we have $P/(2\pi b)=e^{\pi^2/(12t)+t/6}/(\sqrt2\,|t|)$, and the left side is
\[
e^{\pi^2/(12t)+t/6}\,e^{V_{-1}(w_0)/t}\Bigl(\frac\pi{|t|}\Bigr)^{1/2}\Bigl|\frac{1+W}{1+2W}\Bigr|^{1/2}\,e^{i(-\pi/2-\pi a+\psi)} .
\]
On the right, $\pi/(t(1+2W))$ has the argument $\pi/2-\nu\in(-\pi/2,\pi/2)$, so its principal root has the argument $\pi/4-\nu/2$; and $(1+W)\,W^{1/2}$ has the argument $\theta+\eta_0/2$ and the modulus $|1+W|\,|W|^{1/2}=|1+W|^{1/2}$, because $|W|\,|1+W|=1$. So $\Pi$ has the same modulus as the left side divided by $|e^{t/6}|=1$, and the arguments differ by
\[
\Bigl(\theta+\frac{\eta_0}2+\frac\pi4-\frac\nu2\Bigr)-\Bigl(-\frac\pi2-\pi a-\frac\pi4+\frac{\theta-\nu}2\Bigr)=\frac{\theta+\eta_0}2+\pi+\pi a=2\pi .
\]
The modulus of $\Pi$: $|e^{\pi^2/(12t)}|=1$ and $|e^{V_{-1}(w_0)/t}|=e^{-\im V_{-1}(w_0)/|t|}=e^{\Vol(z)/|t|}$ by Lemma \ref{lem:crit} (ii).
\end{proof}

\subsection{Proof of Theorem \ref{thm:volume}}
Let $x=1/X$, so $t=-2\pi i/X$, $\pi/|t|=X/2$ and $\Vol(z)/|t|=\kappa$. By Theorem \ref{thm:even},
\[
F(z;q_0)=\underbrace{-i\,P\,e^{-\pi ia}\,I\bigl((a-1)/b\bigr)}_{=:\ \Pi(1+\rho_1)}+\underbrace{i\,P\,e^{-\pi ia}\,J(a/b)}_{=:\ E_J}+\underbrace{i\,P\,e^{-\pi ia}\,z^X\,I(a/b)}_{=:\ E_{\mathrm{dec}}} .
\]
By Theorem \ref{thm:integrals} (ii) at real $x$ and Lemma \ref{lem:leading}, the first term is $\Pi\,e^{t/6}(1+O(t))$, so $|\rho_1|\le C(a)/X$ for $X\ge X_0(a)$; for the finitely many smaller $X$ the numbers $\rho_1$ and (below) $\rho_2$ are finite, and we enlarge $C(a)$, $C'(a)$. By Proposition \ref{prop:J}, $|E_J|\le1/(2\sqrt2\sin\pi a)$ for every $X$, since $|e^{-\pi ia}|=1$. By Theorem \ref{thm:integrals} (i) at real $x$, with $1+W_1=-W$ and $1+2W_1=-(1+2W)$,
\begin{align*}
|E_{\mathrm{dec}}|&=\frac{|P|}{2\pi b}\,\Bigl|\frac{2\pi t\,W}{1+2W}\Bigr|^{1/2}e^{-\Vol(z)/|t|}\,(1+\rho_2)\\
&=\Bigl(\frac X2\Bigr)^{1/2}\Bigl(\frac{|W|}{|1+2W|}\Bigr)^{1/2}e^{-\kappa}\,(1+\rho_2),\qquad|\rho_2|\le\frac{C'(a)}X,
\end{align*}
because $|P|/(2\pi b)=1/(\sqrt2\,|t|)$ and $|z^X|=1$. The constants are locally bounded in $a$ because those of Theorem \ref{thm:integrals} are. Finally $|F(z;q_0)|=|\Pi|\,|1+\rho_1+(E_J+E_{\mathrm{dec}})/\Pi|$ with $|\Pi|=(X/2)^{1/2}|(1+W)/(1+2W)|^{1/2}e^\kappa$, and $(E_J+E_{\mathrm{dec}})/\Pi\to0$, so $\log|F(z;q_0)|=\kappa+O(\log X)$. \qed

\begin{corollary}\label{cor:relative}
In Theorem \ref{thm:volume},
\[
\Bigl|\frac{F(z;e^{2\pi i/X})}\Pi-1\Bigr|\le\frac{C(a)}X+T_J+T_{\mathrm{dec}}\Bigl(1+\frac{C'(a)}X\Bigr),
\]
where
\[
T_J=\frac{e^{-\kappa}}{2\,X^{1/2}\sin\pi a}\,\Bigl|\frac{1+2W}{1+W}\Bigr|^{1/2},\qquad T_{\mathrm{dec}}=|W|\,e^{-2\kappa}.
\]
\end{corollary}

\begin{proof}
$|E_J|/|\Pi|\le T_J$ by the formula for $|\Pi|$, and $|E_{\mathrm{dec}}|/|\Pi|=(|W|/|1+W|)^{1/2}e^{-2\kappa}(1+\rho_2)=|W|\,e^{-2\kappa}(1+\rho_2)$, because $|1+W|=1/|W|$.
\end{proof}

\begin{remark}[The figure-eight knot]\label{rem:fig8}
At $z=-1$ we have $W=e^{2\pi i/3}$, $|(1+W)/(1+2W)|=3^{-1/2}$ and $\Vol(-1)=D_{BW}(e^{\pi i/3})=1.0149416\ldots$, so $|F(-1;e^{2\pi i/X})|\sim3^{-1/4}\,(X/2)^{1/2}\,e^{X\Vol(-1)/2\pi}$. Andersen and Hansen \cite[Theorem 1]{AH} prove for the Kashaev invariant of the figure-eight knot, $\langle4_1\rangle_N=\sum_{m<N}\prod_{l\le m}|1-e^{2\pi il/N}|^2$, that $\langle4_1\rangle_N\sim3^{-1/4}N^{3/2}e^{N\Vol(4_1)/2\pi}$, where $\Vol(4_1)=2\Vol(-1)$ is the volume of the complement, which consists of two regular ideal tetrahedra. With $N=X/2$ the two exponents agree, and
\[
\bigl|F(-1;e^{2\pi i/X})\bigr|\ \sim\ \frac2X\,\langle4_1\rangle_{X/2}\qquad(X\to\infty,\ X\ \text{even}).
\]
For the other $z$ on the unit circle the tetrahedron of shape $-\overline W$ takes the place of the regular one; we do not know a manifold behind it.
\end{remark}

\begin{remark}[What is not proved]\label{rem:uniform}
The terms $T_J$ and $T_{\mathrm{dec}}$ are explicit, and $0.618<|W|<1.619$. The constants $C(a)$, $C'(a)$ come from Laplace's method on contours that depend on $a$, and the proofs do not bound them as $a\to0$ or $a\to1$, where the critical points approach the edge of the strip and $\Vol(z)\to0$. In the computations of Section \ref{sec:comp}, $X|\rho_1|$ is close to $1.6$, $1.45$, $1.19$ at $a=\frac12$, $0.3$, $0.75$ and $X|\rho_2|$ close to $0.2$. Here $\rho_1$ contains the factor $e^{t/6}$, which alone gives $2\pi/6$, and $\rho_2$ compares moduli; the relative error of $I(a/b)$ itself in Theorem \ref{thm:integrals} (i) has a phase and is larger: $X$ times it is $0.55$, $0.26$, $0.37$ at these $a$ and $X=128$. Towards the two ends the behaviour is not the same. At $a=0.05$ and $a=0.02$ the computations give $\rho_1=e^{t/6}-1-E_{\mathrm{dec}}/\Pi+r$ with $X|r|\le0.13$: the growing integral contains the exponentially small term $-E_{\mathrm{dec}}$, which in $F$ cancels against $E_{\mathrm{dec}}$. By Theorem \ref{thm:integrals} (i) and Lemma \ref{lem:leading},
\[
\frac{E_{\mathrm{dec}}}\Pi=-z^X\Bigl(\frac W{1+W}\Bigr)^{1/2}\exp\Bigl(\frac{V_0(w_1)-V_{-1}(w_0)}t+\frac t6\Bigr)\,(1+O(1/X))
\]
with the principal root (the two roots have the arguments $-\frac\pi4+\frac12(\eta_0-\nu)$ and $-\frac\pi4+\frac12(\theta-\nu)$ in the notation of that lemma, since also $\re(W/(1+2W))>0$). Its phase is not a power of $z$: it turns with $X$ at the rate $2\pi a+\re(V_0(w_1)-V_{-1}(w_0))/(2\pi)$, and $\re(V_0(w_1)-V_{-1}(w_0))/(2\pi^2)=\frac35-a+O(a^2)$ as $a\to0$ (compare the exponents $\frac1{30}$ and $\frac{19}{30}$ of $p$ in Theorem \ref{thm:classical} (i), which differ by $\frac35$). Alone, this term has the modulus $T_{\mathrm{dec}}(1+\rho_2)$, and it makes $\sup_XX|\rho_1|$ about $|W|\,\pi/(e\Vol(z))$, which is about $0.62/a$ as $a\to0$ (the supremum is reached near $X=\pi/\Vol(z)$). At $a=0.95$ and $a=0.98$, $X|\rho_1|$ is $1.15$ for all $X$ tested, and there $E_{\mathrm{dec}}$ is not cancelled. So numerically the constant $C(a)$ has to grow like $1/a$ as $a\to0$, but only because of a term that cancels in $F$. For odd $X$ the dual nome tends to $-1$, the dual series do not tend to $1$, and the series $F(z;q)$ has no finite radial limit in general; this case and the other roots of unity are planned for a later part.
\end{remark}

\section{The classical points}\label{sec:classical}

In this section $x\in\HH$, $r=p^{1/2}=e^{-\pi i/(2x)}$, $r^\alpha=p^{\alpha/2}$, and $\mathsf G$, $\mathsf H$ are the Rogers--Ramanujan functions
\[
\mathsf G(y)=\sum_{n\ge0}\frac{y^{n^2}}{(y;y)_n},\qquad\mathsf H(y)=\sum_{n\ge0}\frac{y^{n^2+n}}{(y;y)_n}\qquad(|y|<1).
\]

\subsection{The series at the special points}
Comparing terms,
\begin{equation}\label{eq:special}
\cW(1/p;p)=\varphi_0(-p),\qquad p\,\cW(p;p)=-\varphi_1(-p),\qquad\cG_0(p;p)=F_0(p),\qquad\cG_1(p;p)=F_1(p),
\end{equation}
for instance $\cW(1/p;p)=\sum_k(-1)^kp^{k^2}(p;p^2)_k$ and $\varphi_0(-p)=\sum_n(-p)^{n^2}(p;p^2)_n$.

\subsection{What is taken from the literature}
\emph{Six identities of Rogers.} For $|y|<1$,
\begin{align}
\sum_{n\ge0}\frac{y^{n^2}}{(y^4;y^4)_n}&=\frac{\mathsf G(y)}{(-y^2;y^2)_\infty},&\sum_{n\ge0}\frac{y^{n^2+2n}}{(y^4;y^4)_n}&=\frac{\mathsf H(y)}{(-y^2;y^2)_\infty},\label{eq:S12}\\
\sum_{m\ge0}\frac{y^{m^2}}{(y;y)_{2m}}&=\frac{\mathsf G(y^4)}{(y;y^2)_\infty},&\sum_{m\ge0}\frac{y^{m^2+m}}{(y;y)_{2m+1}}&=\frac{\mathsf H(-y)}{(y;y^2)_\infty},\label{eq:S34}\\
\sum_{m\ge0}\frac{y^{m^2+m}}{(y;y)_{2m}}&=\frac{\mathsf G(-y)}{(y;y^2)_\infty},&\sum_{m\ge0}\frac{y^{m^2+2m}}{(y;y)_{2m+1}}&=\frac{\mathsf H(y^4)}{(y;y^2)_\infty}.\label{eq:S56}
\end{align}
In Slater's list \cite{Sl} these are the identities 20, 16, 79, 94, 99, 96; we quote the numbers and the forms from \cite[Appendix A, (A.45), (A.44), (A.158), (A.161), (A.159), (A.162)]{Si}, where they are attributed to Rogers.

\emph{The transformation of the Rogers--Ramanujan pair.} For $\tau\in\HH$ let $\mathfrak g(\tau)=e^{-2\pi i\tau/60}\,\mathsf G(e^{2\pi i\tau})$ and $\mathfrak h(\tau)=e^{22\pi i\tau/60}\,\mathsf H(e^{2\pi i\tau})$, and $\omega=e^{2\pi i/60}$. Then
\begin{equation}\label{eq:Q1}
\begin{pmatrix}\mathfrak g\\\mathfrak h\end{pmatrix}(\tau+1)=\begin{pmatrix}\omega^{-1}&0\\0&\omega^{11}\end{pmatrix}\begin{pmatrix}\mathfrak g\\\mathfrak h\end{pmatrix}(\tau),\qquad
\begin{pmatrix}\mathfrak g\\\mathfrak h\end{pmatrix}(-1/\tau)=\frac2{\sqrt5}\begin{pmatrix}s_2&s_1\\s_1&-s_2\end{pmatrix}\begin{pmatrix}\mathfrak g\\\mathfrak h\end{pmatrix}(\tau).
\end{equation}
The first rule is clear. The second is classical; for the quotient $\mathfrak h/\mathfrak g$ it is \cite[(4.10)]{D}, and the vector form follows from the product formulas of $\mathsf G$, $\mathsf H$ as quotients of theta constants and $\eta$ \cite[(4.7)--(4.9)]{D} and the transformation of $\eta$.

\subsection{Three lemmas}

\begin{lemma}\label{lem:casorati}
For $|Q|<1$ let $H(y;Q)=\sum_{m\ge0}y^mQ^{m^2/4}/(Q;Q)_m$, with a fixed fourth root $Q^{1/4}$. Then
\[
H(1;Q)\,H(-Q^{1/2};Q)+H(-1;Q)\,H(Q^{1/2};Q)=2 .
\]
\end{lemma}

\begin{proof}
Since $(1-Q^m)/(Q;Q)_m=1/(Q;Q)_{m-1}$, we have $H(y;Q)-H(Qy;Q)=y\,Q^{1/4}\,H(Q^{1/2}y;Q)$. Let $w(y)=H(y)H(-Q^{1/2}y)+H(-y)H(Q^{1/2}y)$. Replacing $H(\pm Qy)$ by $H(\pm y)\mp yQ^{1/4}H(\pm Q^{1/2}y)$ in $w(Q^{1/2}y)$, the two products of $H(Q^{1/2}y)$ and $H(-Q^{1/2}y)$ cancel, and $w(Q^{1/2}y)=w(y)$. So $w(y)=w(Q^{n/2}y)\to w(0)=2$.
\end{proof}

\begin{lemma}\label{lem:T}
With $r=p^{1/2}$,
\begin{align*}
\mathsf G(q^4)&=q^{1/15}\,\tfrac2{\sqrt5}\bigl[s_2\,r^{-1/60}\mathsf G(r)+s_1\,r^{11/60}\mathsf H(r)\bigr],\\
\mathsf H(q^4)&=q^{-11/15}\,\tfrac2{\sqrt5}\bigl[s_1\,r^{-1/60}\mathsf G(r)-s_2\,r^{11/60}\mathsf H(r)\bigr],\\
\mathsf G(-q)&=q^{1/60}\,\tfrac2{\sqrt5}\bigl[s_1\,r^{-1/60}\mathsf G(-r)+s_2\,r^{11/60}\mathsf H(-r)\bigr],\\
\mathsf H(-q)&=q^{-11/60}\,\tfrac2{\sqrt5}\bigl[s_2\,r^{-1/60}\mathsf G(-r)-s_1\,r^{11/60}\mathsf H(-r)\bigr].
\end{align*}
\end{lemma}

\begin{proof}
Let $\sigma=-1/(4x)$, so $r=e^{2\pi i\sigma}$ and $-1/\sigma=4x$. The second rule of \eqref{eq:Q1} at $\tau=\sigma$ gives the first line, because $\mathfrak g(4x)=q^{-1/15}\mathsf G(q^4)$ and $\mathfrak h(4x)=q^{11/15}\mathsf H(q^4)$.

For the second line, $-q=e^{2\pi i(x+1/2)}$ and $-r=e^{2\pi i(\sigma+1/2)}$, and $\sigma+\frac12=(x-\frac12)/(2x)$ is obtained from $\tau'=x+\frac12$ by the chain $\tau'\mapsto\tau'-1\mapsto-1/(\tau'-1)\mapsto-1/(\tau'-1)-2\mapsto$ its negative reciprocal; all points of the chain lie in $\HH$. With $\mathcal T=\operatorname{diag}(\omega^{-1},\omega^{11})$ and $\mathcal S$ the matrix of the second rule, $\mathcal S^2=1$, this gives $(\mathfrak g,\mathfrak h)^T(x+\frac12)=\mathcal T\mathcal S\mathcal T^2\mathcal S\,(\mathfrak g,\mathfrak h)^T(\sigma+\frac12)$, and a computation in $\mathbb Q(\omega)$, with $s_1=(\omega^6-\omega^{-6})/(2i)$, $s_2=(\omega^{12}-\omega^{-12})/(2i)$, $i=\omega^{15}$ and $\sqrt5=4s_1s_2$, gives
\[
\mathcal T\mathcal S\mathcal T^2\mathcal S=\frac2{\sqrt5}\begin{pmatrix}s_1&s_2\,\omega^{-6}\\s_2\,\omega^6&-s_1\end{pmatrix}.
\]
Since $\mathfrak g(x+\frac12)=e^{-\pi i/60}q^{-1/60}\mathsf G(-q)$ and $\mathfrak h(x+\frac12)=e^{11\pi i/60}q^{11/60}\mathsf H(-q)$, and the same with $(\sigma,r)$ in place of $(x,q)$, the phases cancel: $\omega^{\mp6}e^{\pm12\pi i/60}=1$.
\end{proof}

\begin{lemma}\label{lem:Dvalues}
The series $D(u)$ of \eqref{eq:D} has the values
\begin{align*}
D(0)&=\tfrac{2\sqrt2}{\sqrt5}\,s_2\,q^{1/40}p^{-1/20},&D(1/b)&=\tfrac{2\sqrt2}{\sqrt5}\,s_1\,q^{1/40}p^{1/20},\\
D(b)&=\tfrac{2\sqrt2}{\sqrt5}\,s_1\,q^{-1/40}p^{-1/20},&D(b+1/b)&=\tfrac{2\sqrt2}{\sqrt5}\,s_2\,q^{-1/40}p^{1/20}.
\end{align*}
\end{lemma}

\begin{proof}
\emph{Bilinear forms.} By Theorem \ref{thm:bilinear}, $D(a/b)=H_e(\zeta;q)H(-\tilde\zeta p;p^2)+H_o(\zeta;q)H(\tilde\zeta p;p^2)$. The four points are $a=0,1,x,x+1$, with $(\zeta,\tilde\zeta p)=(1,p)$, $(-1,1)$, $(q^{1/2},-p)$, $(-q^{1/2},-1)$; and $H_e(-y)=H_e(y)$, $H_o(-y)=-H_o(y)$. By \eqref{eq:S34} and \eqref{eq:S56} at $y=q$,
\begin{align*}
(q;q^2)_\infty\,H_e(1;q)&=\mathsf G(q^4),&(q;q^2)_\infty\,H_o(1;q)&=q^{1/4}\,\mathsf H(-q),\\
(q;q^2)_\infty\,H_e(q^{1/2};q)&=\mathsf G(-q),&(q;q^2)_\infty\,H_o(q^{1/2};q)&=q^{3/4}\,\mathsf H(q^4),
\end{align*}
and by \eqref{eq:S12} at $y=\pm r$, since $H(y;p^2)=\sum_ny^nr^{n^2}/(r^4;r^4)_n$ and $(-r^2;r^2)_\infty=(-p;p)_\infty$,
\[
(-p;p)_\infty\cdot\bigl(H(\pm1;p^2),\ H(\pm p;p^2)\bigr)=\bigl(\mathsf G(\pm r),\ \mathsf H(\pm r)\bigr).
\]
Hence, with $\Delta=(q;q^2)_\infty(-p;p)_\infty$,
\begin{align*}
\Delta\,D(0)&=\mathsf G(q^4)\mathsf H(-r)+q^{1/4}\mathsf H(-q)\mathsf H(r),&\Delta\,D(1/b)&=\mathsf G(q^4)\mathsf G(-r)-q^{1/4}\mathsf H(-q)\mathsf G(r),\\
\Delta\,D(b)&=\mathsf G(-q)\mathsf H(r)+q^{3/4}\mathsf H(q^4)\mathsf H(-r),&\Delta\,D(b+1/b)&=\mathsf G(-q)\mathsf G(r)-q^{3/4}\mathsf H(q^4)\mathsf G(-r).
\end{align*}

\emph{The collapse.} Insert Lemma \ref{lem:T}. In each of the four expressions the two terms with equal letters cancel ($\mathsf H(r)\mathsf H(-r)$ in the first and the third, $\mathsf G(r)\mathsf G(-r)$ in the second and the fourth; the powers of $q$ agree because $\frac14-\frac{11}{60}=\frac1{15}$ and $\frac34-\frac{11}{15}=\frac1{60}$), and what remains is a multiple of $\mathsf G(r)\mathsf H(-r)+\mathsf G(-r)\mathsf H(r)=2\,(-p;p)_\infty^2$, by Lemma \ref{lem:casorati} with $Q=p^2$. So the four right sides are
\[
\tfrac4{\sqrt5}\,(-p;p)_\infty^2\cdot\bigl(s_2\,q^{1/15}p^{-1/120},\ \ s_1\,q^{1/15}p^{11/120},\ \ s_1\,q^{1/60}p^{-1/120},\ \ s_2\,q^{1/60}p^{11/120}\bigr).
\]

\emph{The products.} By Euler, $(-p;p)_\infty(p;p^2)_\infty=1$ and $(-q;q)_\infty(q;q^2)_\infty=1$, and the two forms of $P$ in \eqref{eq:P} give $(q;q^2)_\infty(p;p^2)_\infty=\sqrt2\,q^{1/24}p^{1/24}$. So $(-p;p)_\infty^2/\Delta=1/(\sqrt2\,q^{1/24}p^{1/24})$, and the statement follows from $\frac1{15}-\frac1{24}=\frac1{40}$, $\frac1{60}-\frac1{24}=-\frac1{40}$, $-\frac1{120}-\frac1{24}=-\frac1{20}$, $\frac{11}{120}-\frac1{24}=\frac1{20}$.
\end{proof}

\subsection{Proof of Theorem \ref{thm:classical} (i) and (ii)}
(i) By Theorem \ref{thm:bilinear}, $I(u)=c\,e^{-\pi iu^2/2}D(u)$ with $c=e^{-\pi i/4}2^{-1/2}q^{-1/24}p^{1/12}$, and $e^{-\pi iu^2/2}$ is $1$, $p^{1/2}$, $q^{-1/4}$, $-q^{-1/4}p^{1/2}$ at $u=0$, $1/b$, $b$, $b+1/b$ (for the last one, $u^2=x+2+1/x$). With Lemma \ref{lem:Dvalues} the exponents are $-\frac1{24}+\frac1{40}=-\frac1{60}$ and $-\frac1{24}-\frac14-\frac1{40}=-\frac{19}{60}$ for $q$, and $\frac1{12}-\frac1{20}=\frac1{30}$ and $\frac1{12}+\frac12+\frac1{20}=\frac{19}{30}$ for $p$.

(ii) We use $J(u)+J(u+1/b)=I(u)$ and \eqref{eq:special}.

\emph{$\psi_1$.} Formula \eqref{eq:exact} at $a=1$, where $z=1$, $T=1/p$ and $e^{-\pi ia}=-1$: $\psi_1(q)=-iP\,[J(1/b)-I(0)\,\varphi_0(-p)-I(1/b)\,\varphi_1(-p)/p]$.

\emph{$\psi_0$.} Formula \eqref{eq:exact} at $a=x+1$, where $z=q$, $T=1/p$, $e^{-\pi ia}=-q^{-1/2}$, $a/b=b+1/b$ and $(a-1)/b=b$: $\psi_0(q)=q\,F(q;q)=-iP\,q^{1/2}\,[J(b+1/b)-I(b)\,\varphi_0(-p)-I(b+1/b)\,\varphi_1(-p)/p]$.

\emph{$f_1$.} Formula \eqref{eq:exactcheck} at $a=0$, where $T=p$: $f_1(q)=-2iP\,[J(0)-I(0)F_0(p)+I(1/b)F_1(p)]$, and $J(0)=I(0)-J(1/b)$.

\emph{$f_0$.} Formula \eqref{eq:exactcheck} at $a=x$, where $1/z=1/q$, $T=p$ and $e^{\pi ia}=q^{1/2}$: $f_0(q)=-2iP\,q^{1/2}\,[J(b)-I(b)F_0(p)+I(b+1/b)F_1(p)]$, and $J(b)=I(b)-J(b+1/b)$.

\emph{The coefficients.} By \eqref{eq:P}, $P=2^{-1/2}q^{-1/6}p^{-1/24}/b$, and $1/b=e^{-\pi i/4}(2\pi/t)^{1/2}$. With (i),
\begin{align*}
2iP\,q^{11/60}I(0)&=2c_+\,p^{-1/120},&2iP\,q^{11/60}I(1/b)&=2c_-\,p^{71/120},\\
2iP\,q^{29/60}I(b)&=2c_-\,p^{-1/120},&2iP\,q^{29/60}I(b+1/b)&=-2c_+\,p^{71/120},
\end{align*}
because $i\,e^{-\pi i/2}=1$, $-\frac16-\frac1{60}+\frac{11}{60}=0=-\frac16-\frac{19}{60}+\frac{29}{60}$, $-\frac1{24}+\frac1{30}=-\frac1{120}$ and $-\frac1{24}+\frac{19}{30}=\frac{71}{120}$. Multiplying the four formulas by $q^{11/60}$, $q^{11/60}$, $q^{-1/60}$, $q^{-1/60}$ gives (ii). \qed

\begin{remark}\label{rem:which}
Adding the laws in pairs, $q^{11/60}(f_1+2\psi_1)$ and $q^{-1/60}(f_0+2\psi_0)$ contain no integral. In the formula of the family this is the relation $J(u)+J(u+1/b)=I(u)$: the two choices $a$ and $a+1$ for the same $z$ differ by a state integral, which at $z=1$ and $z=q$ is a power of $q$ and $p$. For $z\ne1$ on the unit circle the corresponding difference is the exponentially large state integral of Theorem \ref{thm:integrals} (ii).
\end{remark}

\subsection{Proof of Theorem \ref{thm:classical} (iii)}
Let $\chi_0(q)=\sum_{n\ge0}q^n/(q^{n+1};q)_n$ and $\chi_1(q)=\sum_{n\ge0}q^n/(q^{n+1};q)_{n+1}$. We use the following statements.

\emph{Watson's relations} \cite{Wa}, in the list of Andrews and Garvan \cite[(2.12)$_R$--(2.14)$_R$, (2.17)$_R$--(2.19)$_R$]{AG}:
\begin{align*}
\varphi_0(-q)+\chi_0(q)&=2F_0(q),&f_0(-q)+2F_0(q^2)-2&=\varphi_0(-q^2)+\psi_0(-q),\\
\chi_1(q)-q^{-1}\varphi_1(-q)&=2F_1(q),&f_1(-q)-2q\,F_1(q^2)&=q^{-1}\varphi_1(-q^2)+\psi_1(-q).
\end{align*}
(In \cite{AG} both sides of each relation of the right column are equated to $\vartheta_4(0,q)\,\mathsf G(q)$ and $\vartheta_4(0,q)\,\mathsf H(q)$.) Replacing $q$ by $-q$ in the right column and using the left column at $q^2$,
\begin{equation}\label{eq:R34}
\psi_0(q)-f_0(q)+2=\chi_0(q^2),\qquad\psi_1(q)-f_1(q)=q\,\chi_1(q^2).
\end{equation}

\emph{The law of $\chi_0$, $\chi_1$} \cite[p.~118]{GM}, which we quote from \cite[(5), (6a), (6b)]{CDS}; we have not seen \cite{GM}. For $\re\alpha>0$, with the nomes $e^{-\alpha}$ and $q_1=e^{-\pi^2/\alpha}$, it expresses $e^{\alpha/120}(\chi_0(e^{-\alpha})-2)$ and $e^{-71\alpha/120}\chi_1(e^{-\alpha})$ by $q_1^{-1/30}(\chi_0(q_1^4)-2)$, $q_1^{71/30}\chi_1(q_1^4)$ and $L(\frac15,5\alpha)$, $L(\frac25,5\alpha)$. At $\alpha=2t$ the nome is $q^2$, the dual nome is $q_1^4=p$, the coefficients $(\pi(5\pm\sqrt5)/(5\alpha))^{1/2}$ are $c_\pm$, and the law reads
\begin{align*}
q^{-1/60}\bigl(\chi_0(q^2)-2\bigr)&=-c_-\,p^{-1/120}\bigl(\chi_0(p)-2\bigr)-c_+\,p^{71/120}\chi_1(p)-\bigl(135t/\pi\bigr)^{1/2}L(\tfrac15,10t),\\
q^{71/60}\,\chi_1(q^2)&=-c_+\,p^{-1/120}\bigl(\chi_0(p)-2\bigr)+c_-\,p^{71/120}\chi_1(p)-\bigl(135t/\pi\bigr)^{1/2}L(\tfrac25,10t).
\end{align*}

\emph{Proof of (iii).} Subtract the laws of (ii) in pairs and use the left column of Watson's relations at the nome $p$, in the form $\chi_0(p)-2=2(F_0(p)-1)-\varphi_0(-p)$ and $p^{71/120}\chi_1(p)=2p^{71/120}F_1(p)+p^{-49/120}\varphi_1(-p)$:
\begin{align*}
q^{11/60}\bigl(\psi_1(q)-f_1(q)\bigr)&=-\tfrac32M_1-c_+\,p^{-1/120}\bigl(\chi_0(p)-2\bigr)+c_-\,p^{71/120}\chi_1(p),\\
q^{-1/60}\bigl(\psi_0(q)-f_0(q)\bigr)&=-\tfrac32M_0-c_-\,p^{-1/120}\bigl(\chi_0(p)-2\bigr)-c_+\,p^{71/120}\chi_1(p).
\end{align*}
By \eqref{eq:R34} the left sides are $q^{71/60}\chi_1(q^2)$ and $q^{-1/60}(\chi_0(q^2)-2)$. Comparing with the law of $\chi_0,\chi_1$: $\frac32M_1=(135t/\pi)^{1/2}L(\frac25,10t)$ and $\frac32M_0=(135t/\pi)^{1/2}L(\frac15,10t)$, and $\frac23\sqrt{135}=\sqrt{60}$. \qed

\begin{remark}\label{rem:second}
(a) Read in the other direction, given (ii) and Watson's relations, (iii) is equivalent to the law of $\chi_0$, $\chi_1$. In the formalisation (Section \ref{sec:comp}) that law is not used: there the two laws of $f_1$ and $f_0$ with the Mordell integrals are proved by the method of Zwegers' thesis (the transformation of an indefinite theta series for the form $5a^2-2b^2$, whose cone sum is Andrews' Hecke-type series for $f_0$, $f_1$), and (iii) follows by comparing them with (ii).

(b) We do not have a proof of (iii) from the integral $J(1/b)$ itself. Such a proof would derive the fifth-order laws from the formula of the family.

(c) Along the family the kernel integral $P\,J(a/b)$ is thus: a Mordell integral at $a=1$; bounded on the unit circle by $1/(2\sqrt2\sin\pi a)$ for $0<a<1$ and real $x$ (Proposition \ref{prop:J}); and at $a=\frac12$ the Borel sum of a divergent series (Remark \ref{rem:minus}). Only the kernel $e^{2\pi as}/(1+e^{2\pi s})$ changes.
\end{remark}

\section{Formalisation, computations, concordance}\label{sec:comp}

\subsection*{Formalisation}
Theorems \ref{thm:exact}, \ref{thm:bilinear} and \ref{thm:classical} are formalised in Lean~4 (version 4.36.0, with Mathlib) in the project repository \url{https://github.com/Quasimondo/mock-theta-census}, folder \texttt{lean/}. The objects are those of Section \ref{sec:setting}: $\im x>0$, $b=x^{1/2}$, $\Phi_b$ by the products \eqref{eq:Phi}, the integrals \eqref{eq:IJ} over $L=e^{-i\delta}\R$ with $0<\delta<\pi/2-\arg b$, and the series from their definitions. The main declarations, in the namespace \texttt{MockTheta}, are:
\begin{itemize}
\item \texttt{N21.n21\_thmA} (Proposition \ref{prop:A}), \texttt{N21.n21\_thmB} (Propositions \ref{prop:rec} and \ref{prop:dual}), \texttt{N21.n21\_thmC} (Theorem \ref{thm:bilinear}) and \texttt{N21.n21\_thmZ} (Theorem \ref{thm:exact} for every $a\in\C$, with the second form of Theorem \ref{thm:bilinear}); file \texttt{MockTheta/N21Z.lean}.
\item \texttt{N21.n21\_propM} (Theorem \ref{thm:classical} (i)), \texttt{N21.n21\_thm16} ((ii)) and \texttt{N21.n21\_thm17} ((iii)); file \texttt{N21Thm17.lean}. The identities \eqref{eq:S12} to \eqref{eq:S56}, Lemma \ref{lem:casorati} and the rules \eqref{eq:Q1} are proved there (\texttt{N21M1.lean}, \texttt{QSeries/Modular}).
\item \texttt{N19.n19\_hyp1617f} (the laws of $f_1$, $f_0$ with the Mordell integrals, by Zwegers' method; \texttt{N19Law.lean}) and \texttt{N19.n19\_thm16} (the four laws with the Mordell integrals; \texttt{N19P306.lean}), which \texttt{n21\_thm17} uses in place of the law of $\chi_0$, $\chi_1$.
\end{itemize}
Of the analytic sections the following are formalised, in part with a different range of $x$:
\begin{itemize}
\item Lemma \ref{lem:Fad}: \texttt{N34.n34\_lemmaPhi} (Faddeev's integral for $\re b>0$, the products, the functional equations, the inversion relation) and \texttt{N43.n43\_lemmaU} ($|\Phi_b|=1$ on $\R$).
\item Lemma \ref{lem:strip} (i), (ii), (iii) and Lemma \ref{lem:outside} (iii): \texttt{N49.n49\_lemmaF}, \texttt{N49.n49\_lemmaB}, for $0<|x|\le\frac14$ and $|\arg x|\le\pi/3$ (the range of this paper is larger).
\item Proposition \ref{prop:J}: \texttt{N43.n43\_lemmaJ}, for every real $x>0$.
\item Lemmas \ref{lem:radial}, \ref{lem:dual}, \ref{lem:cont} in the form needed, and Theorem \ref{thm:even}: \texttt{N51.n51\_R1} (the radial limit for $|z|=1$), \texttt{N51.n51\_W\_T\_tendsto} (the dual series along the path), \texttt{N47.n47\_lemmaR3} and \texttt{N51.n51\_thm14}, for every even $X\ge2$ and every real $a\le1$.
\item Lemma \ref{lem:laplace}: \texttt{N51.n51\_lemmaL}, with the contour in a real parameter.
\item Theorem \ref{thm:integrals} (i), in the whole sector $0\le\arg x\le\pi/3$: \texttt{N54.n54\_s\_thm7}, with Lemma \ref{lem:decline} (ii) as \texttt{N54.n54\_a\_lemmaV}; Theorem \ref{thm:integrals} (ii), for real $x\to0^+$ and for $0\le\arg x\le\varepsilon(a)$ with $\varepsilon(a)=\arctan(\Vol(z)/1800)$, with constants that are uniform for $a$ in compact subsets of $(0,1)$: \texttt{N67.n67\_u\_thm13}.
\item Theorem \ref{thm:volume} and Corollary \ref{cor:relative}: \texttt{N54.n54\_a\_thm15p}, with the four statements on $\Pi$, $\rho_1$, $E_J$, $E_{\mathrm{dec}}$ and the bound with $T_J$, $T_{\mathrm{dec}}$; the limit of the theorem is in \texttt{N51.n51\_thm15}.
\end{itemize}
So each of the theorems of Section \ref{sec:setting} has a formal proof. Of the lemmas of Sections \ref{sec:faddeev} to \ref{sec:even}, only those listed above are formalised in the form in which they are stated here. Each formal statement was compared with the written one by a second model; the comparison is the file \texttt{docs/lean-review.md} of the repository.

\subsection*{Computations}
The ancillary files contain five programs (Python~3 with mpmath; the second, third and fourth also use numpy) with their logs. They compute the objects from their definitions: $\Phi_b$ from the products for $x\in\HH$ and from Faddeev's integral for real $x$, the integrals by quadrature along $L$, the series by summation.
\begin{itemize}
\item \texttt{anc/verify\_exact.py} (Sections \ref{sec:setting} to \ref{sec:bilinear}; 30 digits, about three minutes): Lemma \ref{lem:bounds}, Propositions \ref{prop:A}, \ref{prop:rec}, \ref{prop:dual}, Theorems \ref{thm:exact} and \ref{thm:bilinear} for real and complex $a$, and Lemma \ref{lem:fourier} (ii), at two points $x$; all to $10^{-22}$ or better.
\item \texttt{anc/verify\_saddle.py} (Sections \ref{sec:faddeev} to \ref{sec:J}; about three minutes): Lemmas \ref{lem:Fad}, \ref{lem:strip}, \ref{lem:crit}, \ref{lem:decline}, \ref{lem:heights}; Theorem \ref{thm:integrals} at $x=1/8,\dots,1/64$ and $a=0.5$, $0.3$, $0.75$, where the deviations of the two quotients from $1$ fall like $x$ (at $x=1/64$ they are between $0.003$ and $0.009$); the integrals over the contours of Sections \ref{sec:dec} and \ref{sec:grow} against those over $L$; Proposition \ref{prop:J} for sixteen pairs $(x,a)$, where the largest value of $|P\,J(a/b)|\,2\sqrt2\sin\pi a$ is $0.966$.
\item \texttt{anc/verify\_even.py} (Section \ref{sec:even}; about eight minutes): Lemmas \ref{lem:radial} and \ref{lem:dual}; Theorem \ref{thm:even} at $X=2,4,6$ with the integrals over $L$ (to $10^{-11}$, four values of $a$) and at $X=10,16$ with the state integrals over the contours of Sections \ref{sec:dec}, \ref{sec:grow}; Lemma \ref{lem:leading} to $10^{-29}$; Theorem \ref{thm:volume} and Corollary \ref{cor:relative} at $X=16,\dots,128$; and the quotient of Remark \ref{rem:fig8}, which is $0.99943$ at $X=1600$.
\item \texttt{anc/verify\_edge.py} (Remark \ref{rem:uniform}; about eight minutes): the numbers of that remark, at $a=0.5$, $0.3$, $0.75$ and towards $a=0$ ($a=0.05$, $0.02$) and $a=1$ ($a=0.95$, $0.98$), with the state integrals over the contours of the proofs.
\item \texttt{anc/verify\_classical.py} (Section \ref{sec:classical}; 30 digits, one minute): \eqref{eq:special}; the identities \eqref{eq:S12} to \eqref{eq:S56} and Lemma \ref{lem:casorati}; the rules \eqref{eq:Q1}, Lemma \ref{lem:T}, and the matrix identity in its proof exactly in $\mathbb Q(\omega)$; Theorem \ref{thm:classical} (i), (ii), (iii) with the integrals by quadrature, to $10^{-24}$; Watson's relations and the law of $\chi_0$, $\chi_1$ as quoted.
\end{itemize}
Double precision limits the tests at real $x$: over $L=e^{-i\delta}\R$ the modulus of the integrand of $I(a'/b)$ has a peak of height about $\exp(\pi a'^2\cot\delta\cdot X/2)$, which exceeds the integral by many orders of magnitude, so beyond $X=6$ the state integrals are computed over the contours of the proofs. The statements were first proved and tested in the addenda of the repository (see the concordance below); there a second model checked each addendum with programs of its own, and further models tested the chain in several rounds, whose reports are in the folder \texttt{docs/}.

\subsection*{Concordance}
The repository uses its own labels. Proposition \ref{prop:A}, Propositions \ref{prop:rec}, \ref{prop:dual} and Theorem \ref{thm:bilinear} are Theorems A, B, C of its addendum v12, and Theorem \ref{thm:exact} is Theorem Z of v18. Section \ref{sec:faddeev} is Lemmas $\Phi$, S, F, D, B of v16 and v19; Lemma \ref{lem:crit} is v18 \S2; Lemma \ref{lem:laplace} is Lemma L of v19 and v26, proved there in outline only. Theorem \ref{thm:integrals} (i) is Theorem 7 of v19 and Theorem 7$'$ of v26, and (ii) is Theorem 13 of v22; Proposition \ref{prop:J} is Lemma J of v23. Lemmas \ref{lem:radial}, \ref{lem:dual}, \ref{lem:cont} are Lemmas R1, R2, R3 of v20 and R3$'$ of v25; Theorem \ref{thm:even} is Theorem 14 of v22 with Theorem 18 (c) of v25; Theorem \ref{thm:volume} and Corollary \ref{cor:relative} are Theorems 15 and 15$'$ of v23 and v27; Lemma \ref{lem:leading} is new here. Theorem \ref{thm:classical} is Proposition M and Theorems 16, 17 of v24, with v30 \S1 for \eqref{eq:R34}. The repository writes $w$ for $e^{2\pi y/b}$ and $t$ for the dual variable $T$ in v12, and $\psi_1^*$ for $F(-1;q)$.

\section*{Use of AI tools}

The proofs and the text of this paper were produced with AI systems (Claude Fable 5.2 and Claude Opus 5.5, Anthropic), which also wrote the formalisation and the programs of Section \ref{sec:comp} and carried out the literature search. The author directed the project and is responsible for the content.

\end{document}